\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{array}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!70!black,citecolor=green!50!black,urlcolor=blue!70!black]{hyperref}

\numberwithin{equation}{section}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{.5\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Pj}{\mathbb{P}}

\newcommand{\Pic}{\operatorname{Pic}}

\title[Plurigenera and local degenerations of twisted logarithmic transforms]
{Exact plurigenera and local Tate degenerations of twisted logarithmic transforms}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}


\begin{document}

\begin{abstract}
For the Alpöge--Claude--Engel construction with logarithmic transformations of multiplicities 3r and 4s, we prove the exact canonical-bundle formula and determine all plurigenera, anti-plurigenera, the torsion order in Kodaira dimension zero, the minimal canonical descent exponent, and the Iitaka fibrations.

We then analyze the local Tate degeneration of the marked framed Albanese elliptic factors of the reduced bielliptic fibres. We distinguish the ambient family with its Gauss--Manin local system, the constant-coordinate model, and the single-valued reference curve. With \(l_0=3\) and \(l_1=2\) and \(N_i=m_i/l_i\), the reference curve has Tate parameter of vanishing order \(l_i\) at \(u=0\) (Kodaira type \(I_{l_i}\)); the cycle carrying the logarithmic period is the quotient-generator cycle, which has monodromy shift by the invariant cycle \(\delta\), not by \(l_i u_i\). The torsion translation produces an isogeny of degree \(m_i\) and changes the framed parameter to a root-of-unity multiple of the \(m_i\)-th root of the reference parameter; the corresponding exponent in \(u\) is \(l_i/m_i=1/N_i\). The reduced denominator \(N_i\) determines the minimal cyclic cover \(u=v^{N_i}\), and the root-of-unity factor \(\xi_i\), intrinsic relative to the fixed period marking, has exact order \(N_i/\gcd(\rho_i,N_i)\). On this cover the Tate parameter has vanishing order one, giving Kodaira type \(I_1\), \(j\)-pole order one, and unipotent local monodromy. We define marked and unmarked descent, prove its equivalence with the lattice and \(j\)-invariant criteria, classify the admissible arithmetic data and isogeny kernels, and isolate the model-dependent constant.

We also prove a rigidity criterion for the cyclic torsion kernel: with the reference torus and kernel fixed, descent to the punctured \(u\)-disc occurs if and only if \(N_i=1\) (equivalently \(r=1\) on the first factor; on the second factor \(N_1=2s>1\), so no admissible data can descend). Thus, outside cover order one, a global presentation requires changing the torsion subgroup; the non-descent statements concern the constant-coordinate model.
\end{abstract}

\maketitle

\section{Introduction}

In this section we introduce the Hopf problem, describe the recent proposed solution and the papers that followed it, and state the questions addressed in this note.

\subsection{The Hopf problem}

In this subsection we recall the Hopf problem and the geometric construction that motivates the paper. The Hopf problem asks whether the six-sphere admits a complex structure. Together with the two-sphere, \(S^6\) is the only sphere that admits an almost complex structure \cite{BS53}, but for a long time it was not known whether it admits a genuine complex structure; in particular, a complex structure on \(S^6\) cannot be Kähler, since \(H^2(S^6;\mathbb R)=0\). The problem was posed by Hopf \cite{Hopf48} and remained one of the central open questions in complex geometry.

A 2026 preprint of Alp\"oge and Claude \cite{AC26} proposes an affirmative solution to the Hopf problem: it completes the \((3,4,\infty)\) modular family of \(2\)-tori at its three special points and claims to obtain a complex structure on \(S^6\). This preprint has not yet appeared in a peer-reviewed journal, and the results of the present paper are accordingly conditional on it. Engel \cite{Eng26} proposed a geometric form of the construction using a rational elliptic surface with singular fibres of types \(\mathrm{IV}^*\), \(\mathrm{III}\) and \(\mathrm{I}_1\), together with logarithmic transformations at two singular fibres. It is this geometric presentation that we use throughout.

Several further 2026 preprints have since developed this proposed construction. Viaclovsky \cite{Via26log} studied logarithmic transformations on the six-sphere and the variants with logarithmic multiplicities \(m_0=3r\), \(m_1=4s\) and torsion data, and \cite{Via26} introduced a two-parameter family of complex structures on \(S^6\). Wang \cite{Wang26} constructed a complex structure on a rational homology six-sphere with two-torsion; Liu and Rollenske \cite{LR26} gave another family of complex structures on \(S^6\); and Yang \cite{Yang26} studied compact complex threefolds fibred by two-dimensional complex tori.

On the analytic side, Katzarkov, Lee, Lupercio, Meersseman and Verjovsky \cite{KLMV26} studied motivic barcodes of complex six-spheres, obtaining in particular the canonical-bundle power formula \(K_X^{12rs}\simeq f^*\mathcal O_{\mathbb P^1}(rs-4s-3r)\) and the toric charts at infinity used below.

\subsection{The results in this note}

In this subsection we describe the main results of the paper and situate them within the construction. The Alp\"oge--Claude--Engel construction of complex structures on \(S^6\), together with the logarithmic-transform variants \cite{Via26log} and the families from the later 2026 preprints discussed above, lies at the interface of complex geometry and the geometry of the six-sphere: the logarithmic transformations provide an explicit analytic mechanism for modifying a toroidal degeneration of abelian surfaces, while the induced complex threefolds are models of direct interest in the study of complex structures on \(S^6\).

The local Tate degeneration analyzed below is also a boundary calculation for one-parameter degenerations of elliptic curves and abelian surfaces. The Tate parameter, the Kodaira--N\'eron type, and the local monodromy determine the unipotent part of the limiting mixed Hodge structure and the monodromy weight filtration at the boundary of the moduli space. In particular, the cyclic cover and the root-of-unity factor computed here record exactly when a marked degeneration descends as a family over a punctured disc and how its framing changes under analytic continuation; these are standard ingredients in compactifications and degeneration problems in complex geometry.

Within this landscape, the results of this note address two independent questions, one global and one local. First, in Section~\ref{sec:canonical} we sharpen the canonical-bundle power formula of \cite{KLMV26} to an identity at the level of line bundles, not merely after raising to the power $12rs$, and derive all plurigenera, anti-plurigenera, torsion orders and Iitaka fibrations.

Second, in Section~\ref{sec:tate} we study the local Tate degeneration of the framed Albanese elliptic factors of the reduced bielliptic fibres as the Engel parameter \(u\to0\). With \(l_0=3\), \(l_1=2\) and \(N_i=m_i/l_i\), the reference curve has Tate parameter $q_i^{(0)}$ of vanishing order \(l_i\); the torsion translation produces an isogeny of degree \(m_i\) and a framed parameter with exponent \(e_i=1/N_i\), becoming single-valued on the minimal cyclic cover \(u=v^{N_i}\) with vanishing order one. Throughout Section~\ref{sec:tate} we distinguish the single-valued reference curve from this fixed-data framed model.

\subsection{Relation to the Hopf problem and to the Alp\"oge--Claude--Engel construction}

This note does not reprove the existence of a complex structure on \(S^6\): that is the claim of the Alp\"oge--Claude preprint \cite{AC26}, in the geometric form of Engel \cite{Eng26}, on which the framework used here is based. More precisely, the proofs depend on the smoothness of the twisted logarithmic quotients and on the four explicit inputs (I1)--(I4) recalled in Section~\ref{sec:prelim}, but not on any topological identification of the constructed threefolds with \(S^6\). Thus, even if the identification with \(S^6\) were revised, the computations below would still apply to the resulting twisted logarithmic quotients.

What the note provides is an analysis of the threefolds \(X_{3r,a_0,4s,a_1}(u)\) produced by the construction and by its logarithmic-transform variants \cite{Via26log}. Conditional on the cited inputs, the results determine the exact canonical line bundle, all plurigenera and anti-plurigenera, the Kodaira dimension, the torsion order in dimension zero, and the Iitaka fibrations of every member of this family, and describe the degeneration of its reduced bielliptic fibres at the two logarithmic-transformation points.

In relation to the Hopf problem, these computations identify the global complex-geometric invariants and the boundary monodromy data that any comparison of the constructed threefolds with \(S^6\) must satisfy; for instance, they show how the canonical and anticanonical behavior depends on \(rs-4s-3r\), that the simply connected locus \(\gcd(3r,4s)=1\) avoids Kodaira dimension zero, and how the local framed elliptic factors degenerate on the minimal cyclic cover. They clarify the structure and the limits of the proposed construction without making any unconditional assertion about the Hopf problem itself.

\subsection{What is new relative to the cited works}

In this subsection we compare the contributions of this note with the cited literature. The power formula $K_X^{12rs}\simeq f^*\mathcal O_{\mathbb P^1}(d)$ and the Kodaira-dimension conclusions on sufficiently divisible pluricanonical powers are due to \cite{KLMV26}; more precisely, their determinant-line calculation already gives the factorization $X\to\mathcal B\to\mathbb P^1$, the canonical-bundle formula $K_X=g^*(K_{\mathcal B}\otimes L)$ (Lemma~F of \cite{KLMV26}), the computation of $L$ and of the character contributions at the two stacky points, the fractional Picard expression $K_X=M_{d/(12rs)}$, and the case $(r,s)=(1,1)$ formula $K_X\simeq\mathcal O_X(-2S_4)$. The contributions of this paper are:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item the reformulation of the canonical bundle as the exact integral line bundle formula of Lemma~\ref{lem:characters}, together with the resulting exact plurigenera and anti-plurigenera, the torsion-order table, the minimal descent index, and the Iitaka fibrations;
  \item the local Tate computation for the fixed-data framed Albanese model, including the corrected reference period and monodromy, \(e_i=1/N_i\), \(h_i=N_i\), \(\xi_i\), the Kodaira--N\'eron type and the local monodromy;
  \item the exhaustion of admissible arithmetic data and isogeny kernels;
  \item a formal separation of the ambient Gauss--Manin family, the constant-coordinate fixed-data model, the single-valued reference curve, and arbitrary global presentations, together with precise marked and unmarked descent criteria;
  \item a globalization criterion for the cyclic torsion kernel, showing that the same reference torus and kernel give a holomorphic family over the punctured \(u\)-disc exactly when \(N_i=1\) (equivalently \(h_i=1\)), and classifying which admissible data require the cyclic base change \(u=v^{N_i}\).
\end{enumerate}
The sharpening in (a) is substantive rather than cosmetic. The determinant-line calculation of \cite{KLMV26} determines the orbifold bundle and its power, but the power formula on multiples of \(12rs\) alone does not determine plurigenera at small indices, the exact torsion order when \(\kappa(X)=0\), anti-plurigenera, or the minimal exponent that descends to the base; these require the explicit integral canonical divisor. The local exponents already computed in \cite{KLMV26} are precisely the characters entering the formula, and we indicate this explicitly in Remark~\ref{rem:KLMVcomparison}; the new point is their assembly into the integral divisor formula and the subsequent exact invariants.

Likewise, (b) shows that the framed parameter is not \(q_i^{(0)}\) but a root-of-unity multiple of the \(m_i\)-th root of the reference Tate parameter, and separates the intrinsic discrete data \(N_i,e_i,h_i,\xi_i\) from the trivialization-dependent constant \(c_i\). Finally, (d) is necessary for interpreting the non-descent results: failure of the constant-coordinate model to descend is not the same statement as non-existence of every global family with the same fibres.

\subsection{Scope and organization}

In this subsection we record how the paper is organized. Section~\ref{sec:prelim} collects the external inputs, notation, recalled monodromy data, and the definitions and preliminary results concerning the ambient family, the constant-coordinate fixed-data model, the reference curve, and the Albanese quotients used throughout. Section~\ref{sec:canonical} proves the exact canonical-bundle identity, derives from it all plurigenera, anti-plurigenera, and Iitaka fibrations, and determines both the torsion order in the Kodaira-dimension-zero case and the minimal canonical exponent descending to the base.

Section~\ref{sec:tate} is largely independent of Section~\ref{sec:canonical}: it distinguishes the ambient Gauss--Manin family, the constant-coordinate fixed-data model, and the single-valued reference curve; computes the framed Tate parameters on their minimal cyclic covers together with the resulting Kodaira types and local monodromies; establishes marked and unmarked descent criteria; exhausts the admissible arithmetic data and isogeny kernels; and proves the globalization criterion for the cyclic torsion kernel.

\section{Preliminaries}\label{sec:prelim}

This section collects all background material used later. The present subsection and Subsection~\ref{subsec:notation} fix the external inputs, notation, and monodromy data used in both Section~\ref{sec:canonical} and Section~\ref{sec:tate}; Subsections~\ref{subsec:threeobjects}--\ref{subsec:torsiontranslation} introduce the three model objects and the quotient and Albanese results needed specifically in Section~\ref{sec:tate}. Each subsection states explicitly where its concepts and results are used.

\subsection{External inputs and conventions}

In this subsection we fix the external inputs and conventions on which all later results depend; they are used in Sections~\ref{sec:canonical} and~\ref{sec:tate}. The paper is written relative to the following four explicit inputs from recent arXiv preprints, and no unstated properties of the construction are used:
\begin{enumerate}[label=(I\arabic*),leftmargin=2.8em]
  \item\label{inp:monodromy} the monodromy matrices and the local construction of the twisted logarithmic quotients, including the smoothness criterion, are those recalled from \cite{Eng26} and \cite{Via26log};
  \item\label{inp:goodred} the good-reduction trivialization and the resulting local period formula are those of \cite[Proposition~3.1, Corollary~3.3]{Eng26};
  \item\label{inp:toric} the toric charts at infinity are those of \cite[Section~4, Section~6]{KLMV26}; they also give connectedness of the fibre at infinity;
  \item\label{inp:power} the power formula $K_X^{12rs}\simeq f^*\mathcal O_{\mathbb P^1}(rs-4s-3r)$ is \cite[Corollary~13]{KLMV26}.
\end{enumerate}
Table~\ref{tab:conventions} records how these conventions are matched. All subsequent results of the paper are proved conditionally on these four new preprint inputs; in particular, the abstract and the main theorems are not unconditional statements. The choice of the limiting \(H^{1,0}\)-eigenline in Lemma~\ref{lem:characters} is not left to an unstated normalization: after introducing the four algebraic candidates and proving the conditional descent of the corresponding residual bundles, we exclude the three incompatible ones using Input~\ref{inp:power}.

\begin{table}[htbp]
\centering
\small
\caption{Compatibility of the imported conventions. All matrices act on column vectors, and covectors act on the right.}
\label{tab:conventions}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Input & Convention used here & Verification \\
\midrule
Monodromy \cite[Lemma~2.1]{Via26log} &
$A_0A_1A_\infty=I$, matrices act on \(H_1\) by column multiplication &
Direct multiplication; covectors transform by $\varphi\mapsto\varphi A_i$ in Lemma~\ref{lem:characters}.\\
\addlinespace
Cyclic generator \cite[Proposition~2.3]{Via26log} &
$\sigma\mapsto\zeta_{m_i}\sigma$, with $\zeta_{m_i}=e^{2\pi\sqrt{-1}/m_i}$ &
The simultaneous inversion of the generator leaves the invariant exponent unchanged (proof of Lemma~\ref{lem:characters}).\\
\addlinespace
Good-reduction model \cite[Proposition~3.1, Corollary~3.3]{Eng26} and linearization \cite[Corollary~2.2]{Eng26} &
$\widehat\tau_i(u)=\dfrac{\log u}{2\pi\sqrt{-1}}+\psi_i(u)$ is the period of the quotient-generator cycle $u_i$; the reference curve has $\tau_i=l_i\widehat\tau_i$ and $q_i^{(0)}=e^{2\pi\sqrt{-1}\tau_i}=u^{l_i}e^{2\pi\sqrt{-1}l_i\psi_i(u)}$ &
This gives the reference parameter \eqref{eq:prelog} of vanishing order $l_i$; its leading coefficient fixes the normalization of $q_i^{(0)}$.\\
\addlinespace
Power formula \cite[Corollary~13]{KLMV26} &
$K_X^{12rs}\simeq f^*\mathcal O_{\mathbb P^1}(rs-4s-3r)$ &
Used only to exclude three of the four Hodge-eigenline candidates in Lemma~\ref{lem:characters}.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Notation and recalled data}\label{subsec:notation}

In this subsection we fix the notation for the rational elliptic surface, the threefold \(X\), its multiple fibres, and its monodromy; these data are used in Sections~\ref{sec:canonical} and~\ref{sec:tate}. Let $\pi:S\to\Pj^1$ be the rational elliptic surface with singular fibres of types $\mathrm{IV}^*$, $\mathrm{III}$ and $\mathrm{I}_1$ over $0,1,\infty$. We use the monodromy basis of \cite[Theorem~5.1]{Eng26} recorded in \cite{Via26log}:

\begin{lemma}[Recalled monodromy data]\label{lem:monodromy}
There is an integral basis $(\delta,a,b,d)$ of $\Lambda=H_1(X(u)_t,\Z)$ such that the monodromy matrices around $0,1,\infty$ are
\[
  A_0=\begin{pmatrix}
    1&-1&0&2\\
    0&-1&-1&6\\
    0&1&0&0\\
    0&0&0&1
  \end{pmatrix},\qquad
  A_1=\begin{pmatrix}
    1&0&1&-3\\
    0&0&1&0\\
    0&-1&0&6\\
    0&0&0&1
  \end{pmatrix},\qquad
  A_\infty=\begin{pmatrix}
    1&0&0&1\\
    0&1&1&0\\
    0&0&1&0\\
    0&0&0&1
  \end{pmatrix}.
\]
They satisfy $A_0A_1A_\infty=I$. Throughout, matrices act on column vectors in the basis $(\delta,a,b,d)$, while covectors are written as row vectors and act on the right. The dual covector $\psi=d^\vee$ is the primitive monodromy-invariant covector, and
\[
  \Lambda^{A_0}=\Z\delta\oplus\Z u_0,\qquad
  \Lambda^{A_1}=\Z\delta\oplus\Z u_1,
\]
where
\[
  u_0=d+2a+2b,\qquad u_1=d+3a+3b,
  \qquad \psi(\delta)=\psi(a)=\psi(b)=0,\quad \psi(d)=1.
\]
In particular $\psi(u_0)=\psi(u_1)=1$.
\end{lemma}

Fix positive integers $r,s$ and put
\[
  m_0:=3r,\qquad m_1:=4s.
\]
For $i=0,1$ choose
\[
  a_i=\frac{\rho_i\delta+n_i u_i}{m_i}\in \frac1{m_i}\Lambda^{A_i},
  \qquad
  v_i:=m_i a_i=\rho_i\delta+n_i u_i\in\Lambda^{A_i},
\]
where $\rho_i,n_i\in\Z$ and
\[
  \gcd(n_i,m_i)=1.
\]
The twisted logarithmic quotient is smooth under this coprimality condition \cite[Proposition~2.3]{Via26log}. We write
\[
  f\colon X=X_{m_0,a_0,m_1,a_1}(u)\longrightarrow\Pj^1
\]
for the resulting compact complex threefold; here \(u\) is the Engel deformation parameter from the introduction (see also Section~\ref{sec:tate}). Let
\[
  B_i:=F_i^{\mathrm{red}},\qquad i=0,1,
\]
be the reduced fibres over $0$ and $1$ (called the reduced bielliptic fibres below), so that
\begin{equation}\label{eq:multiples}
  m_0B_0=f^*(0),\qquad m_1B_1=f^*(1).
\end{equation}

The canonical-bundle formula of \cite[Corollary~13]{KLMV26}, in the form used here, states that
\begin{equation}\label{eq:KLMV}
  K_X^{12rs}\simeq f^*\mathcal O_{\Pj^1}(rs-4s-3r).
\end{equation}

\subsection{The ambient family, the fixed-data model, and the reference curve}\label{subsec:threeobjects}

In this subsection we introduce and distinguish the three objects that will be compared throughout Section~\ref{sec:tate}. It is essential to distinguish three related objects that are often denoted by the same symbol in the literature.

\begin{enumerate}[label=(\Alph*),leftmargin=2.6em]
  \item \emph{The ambient global presentation.} Pulling Engel's construction to the logarithmic universal cover $\widetilde\Delta_u^*$ gives a holomorphic family of central tori $\mathcal T_i$ with a Gauss--Manin local system $\mathcal H_i$ on which the loop around \(u=0\) acts by the monodromy $T_i$ of Lemma~\ref{lem:monodromyW}. On $\widetilde\Delta_u^*$ there is a marked flat trivialization of $\mathcal H_i$; the logarithmic-transformation gluing is specified by a torsion class $a_i(u)\in\mathcal H_i\otimes\mathbb Q$ whose coordinates in a holomorphic trivialization may depend on the chosen presentation. A global presentation over $\Delta_u^*$ is a holomorphic family of quotients together with a deck-invariant identification of its local system with $\mathcal H_i$ and its gluing section; this is made precise in Definition~\ref{def:globalpresentation} below. The fibre at a fixed value of \(u\) is the smooth member $X_{3r,a_0,4s,a_1}(u)$ of Section~\ref{sec:canonical}. Nothing in the construction of an individual fibre distinguishes among different choices of presentation that yield the same torsion class.
  \item \emph{The constant-coordinate fixed-data model.} One fixes a branch of $\log u$ and a constant coordinate vector
  \[
    a_i=\frac{\rho_i\delta+n_i u_i}{m_i}\in\frac1{m_i}\Lambda^{A_i}
  \]
  and transports the period lattice along this marking. This defines the marked lattices $\Lambda_i^{\mathrm{fr}}$ and their quotients on $\widetilde\Delta_u^*$ by the explicit formulas below. It is single-valued over $\Delta_u^*$ only when the deck transformation preserves the marked lattice; in general its minimal single-valued model is on the cyclic cover $u=v^{h_i}$.
  \item \emph{The reference curve.} The good-reduction model produces the quotient-generator period $\widehat\tau_i(u)=\log u/(2\pi i)+\psi_i(u)$ and the single-valued reference Tate parameter $q_i^{(0)}(u)=u^{l_i}c_i+O(u^{l_i+1})$, of vanishing order $l_i$, and hence the elliptic curve $E_i^{(0)}(u)=\C/(\Z+\Z\tau_i(u))$ with $\tau_i=l_i\widehat\tau_i$ over $\Delta_u^*$. Its dependence on $u$ is independent of the torsion translation and of the fixed-data presentation. Here $l_0=3$ and $l_1=2$.
\end{enumerate}

The exact canonical-bundle and plurigenera results of Section~\ref{sec:canonical} concern the fibre $X_{3r,a_0,4s,a_1}(u)$ at a fixed \(u\) and are insensitive to the choice between (A) and (B). By contrast, the Tate computations in Section~\ref{sec:tate} are computations of the constant-coordinate model (B) and its relation to the reference curve (C). They apply to an arbitrary global presentation (A) only after one specifies its trivialization and the resulting holomorphic function \(a_i(u)\); see Proposition~\ref{prop:comparison}. In particular, when \(h_i>1\), the multivaluedness of the constant-coordinate Tate parameter is a statement about the presentation (B), not an obstruction to the existence of some presentation (A) with single-valued \(j\)-invariant.

\subsection{The two elliptic factors in the local model}\label{subsec:twofactors}

In this subsection we introduce the local base coordinates, the central torus, the local period formula, the reference elliptic curve, and the framed Albanese model. These constructions will be used in Subsection~\ref{subsec:torsiontranslation} to identify the Albanese factor of the reduced fibre and throughout Section~\ref{sec:tate} to compute its degeneration and descent. \begin{definition}[Local base changes and central torus]\label{def:localmodel}
Fix $i\in\{0,1\}$. The letter $u$ keeps its meaning from the introduction: it is the Engel deformation parameter of \(X(u)\). We must distinguish it from the local base coordinate on $\mathbb P^1$ and from the base changes used to construct the logarithmic transform. Let therefore:
\begin{itemize}[leftmargin=2em]
  \item $\lambda$ denote a local coordinate on the base $\mathbb P^1$ near $p_i\in\{0,1\}$;
  \item $\mathfrak{d}_0=3$ and $\mathfrak{d}_1=4$, and let $\lambda=z^{\mathfrak{d}_i}$ be the finite-monodromy trivializing cover (the degree $\mathfrak{d}_i$ is only a local base-change degree and is unrelated to \(d=rs-4s-3r\));
  \item after the further base change $z=\sigma^{m_i/\mathfrak{d}_i}$, let $\sigma$ satisfy
  \[
    \lambda=\sigma^{m_i}.
  \]
  This is the degree-$m_i$ covering on which the logarithmic transformation of multiplicity $m_i$ is defined \cite[Section~2.1]{Via26log}.
\end{itemize}
Let $\mathcal T_i\to\Delta_\sigma$ be the smooth torus family obtained by pulling Engel's good-reduction model back to this degree-$m_i$ covering \cite[Corollary~3.3]{Eng26}, and let
\[
  A(u):=\mathcal T_{i,0}(u)
\]
be its central smooth abelian surface at the Engel parameter \(u\). We write \(A=A(u)\) when $u$ is fixed; similarly, the period lattices and Tate coordinates below depend on $u$ or on a chosen point $\widetilde u$ of the logarithmic universal cover, and this dependence is suppressed only when it is harmless. The symmetry \(L\) acts on the locally constant lattice
\[
  \Lambda:=H_1(A(u),\mathbb Z).
\]
\end{definition}

The quotient of the central torus $A(u)$ by the cyclic group generated by the combined action of $L$ and the torsion translation $a_i$ is the reduced bielliptic fibre over $p_i$; its Albanese elliptic factor is the object whose degeneration with respect to the Engel parameter $u$ is studied in Section~\ref{sec:tate}. We work with the full cover $\lambda=\sigma^{m_i}$ so that no choice of a branch of $z=\lambda^{1/\mathfrak{d}_i}$ is required. The Tate parameter in Section~\ref{sec:tate} is a function of the Engel parameter $u$ on the punctured $u$-disc (and on its logarithmic universal cover \(\widetilde\Delta_u^*\)); limits as $u\to0$ are taken in the Tate model of the elliptic factors, and are not limits in the local base coordinate $\lambda$.

\begin{remark}[Notational conventions]\label{rem:localnotation}
We adopt the following notational conventions throughout the paper: $A$ denotes the central torus \(\mathcal T_{i,0}(u)\), whereas \(A_0,A_1,A_\infty\) are the monodromy matrices of Lemma~\ref{lem:monodromy}; $\lambda$ denotes the local base coordinate on \(\mathbb P^1\) near \(p_i\), while \(q_i^{(0)}\) denotes the Tate parameter of \(E_i^{(0)}\); and \(\mathfrak{d}_i\in\{3,4\}\) is the local finite-monodromy degree, unrelated to \(d=rs-4s-3r\). The symbol \(L_i=\mathbb Z\varepsilon_i\oplus\mathbb Z u_i\subset\Lambda\) is reserved for the fixed-period lattice; its image under the invariant differential \(\alpha\) will be denoted explicitly by \(\alpha(L_i)\).
\end{remark}

\begin{definition}[Descent and minimality conventions]\label{def:descentconventions}
We also fix the descent conventions once and for all. The families constructed from the logarithmic universal cover are first defined over \(\widetilde\Delta_u^*\). Marked and unmarked descent to a cyclic cover \(\pi_k:\Delta_v^*\to\Delta_u^*\), \(u=v^k\), are formalized in Definition~\ref{def:descent}.

When we speak of a \emph{minimal cyclic cover}, we mean minimal among covers of the form \(u=v^k\), \(k\in\mathbb Z_{\ge1}\); we do not claim minimality among arbitrary finite covers or correspondences. Statements about the reference curve \(E_i^{(0)}(u)\) and the framed Albanese model \(\mathcal E_i^{\mathrm{fr}}\) always specify which model and which marking is meant. All non-descent statements in Section~\ref{sec:tate} concern the constant-coordinate fixed-data local model whose scope is specified in Remark~\ref{rem:descentmodel}, and are compared with arbitrary global presentations in Proposition~\ref{prop:comparison}.
\end{definition}

\begin{remark}[Choice of good-reduction trivialization]\label{rem:goodreductiontriv}
For each $i$ we fix once and for all a local good-reduction trivialization $\mathfrak t_i$ over $p_i$. The holomorphic function $\psi_i$, the period $\widehat\tau_i$, the reference Tate parameter $q_i^{(0)}$, the leading constant $c_i$, and the reference curve $E_i^{(0)}$ are all those attached to this fixed $\mathfrak t_i$. Statements whose formulation depends on $\mathfrak t_i$ are identified explicitly in Section~\ref{sec:tate}; in particular, the transformation of $c_i$ under a change of $\mathfrak t_i$ is recorded in Remark~\ref{rem:modeldependence}. The invariants $N_i,e_i=1/N_i,h_i=N_i,\xi_i$ and the Kodaira type are independent of this choice.
\end{remark}

\begin{remark}[Logarithmic universal cover]\label{rem:logcover}
During the remainder of the argument, $\widetilde u$ always denotes a point of the logarithmic universal cover $\widetilde\Delta_u^*$ with $u=\exp(2\pi\sqrt{-1}\,t_u)$; a family over the punctured $u$-disc is obtained from a family over $\widetilde\Delta_u^*$ only when the relevant period lattice is invariant under the deck transformation, and the descent statements in Section~\ref{sec:tate} specify exactly when this happens. Table~\ref{tab:descentobjects} summarizes the three objects appearing in the fixed-data calculation and their descent properties; all minimality statements for covers are understood among cyclic covers of the form $u=v^k$.

\end{remark}

\begin{table}[htbp]
\centering
\small
\caption{Reference curve, fixed-data framed marked model, and its underlying unmarked curve. Here $N_i=m_i/l_i$, $e_i=l_i/m_i=1/N_i$, $h_i=N_i$, so $h_ie_i=1$.}
\label{tab:descentobjects}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}@{}}
\toprule
Object & Natural domain & Minimal cyclic cover & Tate parameter / $j$ & Descent to $u$ \\
\midrule
Reference $E_i^{(0)}$ &
$\Delta_u^*$ (Tate parameter extends to $\Delta_u$) &
none required &
$q_i^{(0)}(u)=c_iu^{l_i}+O(u^{l_i+1})$; $j$ pole order $l_i$ in $u$ &
always single-valued; type $I_{l_i}$ \\[1mm]
Framed marked lattice of the constant-coordinate model &
$\widetilde\Delta_u^*$; marked basis on a branch &
$u=v^{h_i}=v^{N_i}$ &
$Q_i(v)=\xi_i(q_i^{(0)}(v^{N_i}))^{1/m_i}=\xi_i(\widehat q_i(v^{N_i}))^{1/N_i}$; vanishes to order $h_ie_i=1$ &
single-valued on $u=v^{N_i}$; on $\Delta_u^*$ iff $N_i=1$ \\[1mm]
Underlying unmarked curve of the constant-coordinate model &
determined by its $j$-invariant &
$u=v^{h_i}=v^{N_i}$ &
$j(Q_i(v))$ has pole order $1$ at $v=0$ &
descends within the fixed-data model over $\Delta_u^*$ iff $N_i=1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope of the descent and non-descent statements]\label{rem:descentmodel}
Throughout Section~\ref{sec:tate}, and in particular in Proposition~\ref{prop:descentframed} and Theorem~\ref{thm:correctedTate}, we work in the \emph{constant-coordinate fixed-data local model} (B) of Subsection~\ref{subsec:threeobjects}: the logarithmic-transformation data are a fixed torsion vector
\[
a_i=\frac{\rho_i\delta+n_i u_i}{m_i}
\]
together with the fixed flat identification of the lattices, and the period lattices are transported along this marking. All assertions about the framed model and about the underlying unmarked curve refer to this fixed-data model on the logarithmic universal cover \(\widetilde\Delta_u^*\).

The monodromy \(T_i\) around \(u=0\), calculated in Lemma~\ref{lem:monodromyW}, fixes \(\delta\) and sends \(u_i\) to \(u_i+\delta\), so it acts on \(a_i\) by
\[
T_i(a_i)=a_i+\frac{n_i}{m_i}\delta=a_i+\frac{n_i}{N_i}\varepsilon_i,
\qquad N_i=\frac{m_i}{l_i}.
\]
Consequently, after \(k\) loops around \(u=0\), the marked period lattice is preserved precisely when
\[
  k\frac{n_i}{N_i}\in\mathbb Z.
\]
Since \(\gcd(n_i,m_i)=1\), one has \(\gcd(n_i,N_i)=1\), so the positive solutions are the multiples of \(h_i=N_i\). Thus the marked period lattice and its Tate parameter in this fixed-data presentation are already single-valued on \(\Delta_u^*\) only when \(N_i=1\), and become single-valued on the minimal cyclic cover \(u=v^{N_i}\) in general. Passing to the underlying unmarked curve replaces the period lattice by its isomorphism class, detected here by the \(j\)-invariant; Proposition~\ref{prop:descentunmarked} shows that in the fixed-data model this \(j\)-invariant still descends to a single-valued function of \(u\) if and only if \(N_i=1\).

This is not a claim that an arbitrary holomorphic family of reduced bielliptic fibres over a punctured disc can have a multi-valued Albanese \(j\)-invariant: for any holomorphic family of compact complex tori over a disc the \(j\)-invariant is automatically single-valued. Rather, if one varies the gluing, the marking, or the holomorphic trivialization along with \(u\) in such a way that a global presentation (A) is obtained, then in general the corresponding torsion class is represented by a holomorphic family \(a_i(u)\) rather than by the constant coordinate vector \(a_i\).

On a simply connected sector one may trivialize and identify this with the constant model at a chosen point, but the identification is not invariant under a loop when \(h_i>1\). In particular, a global presentation with a different trivialization or a different torsion subgroup can have a single-valued \(j\)-invariant even when the constant-coordinate presentation does not; Proposition~\ref{prop:globalization} shows that, when \(h_i>1\), this necessarily changes the cyclic torsion subgroup and hence the logarithmic data, and therefore does not describe the same member of the construction. The reference curve \(E_i^{(0)}(u)\) is unaffected by this phenomenon and is always single-valued.
\end{remark}

In the monodromy basis $(\delta,a,b,d)$ of Lemma~\ref{lem:monodromy}, the lattice action of the cyclic symmetry $L$ on $A$ is represented by the matrix $A_i$ for $i=0,1$. This is the local monodromy identification recalled in Input~\ref{inp:monodromy} and in \cite[Lemma~2.1, Proposition~2.3]{Via26log}; accordingly we identify $L$ with its matrix $A_i$ in this basis. In particular, the linear part $L$ of the cyclic symmetry on $A$ satisfies the characteristic polynomial
\[
  \det(tI-L)=\det(tI-A_i)=
  \begin{cases}
    (t-1)^2(t^2+t+1),&i=0,\\
    (t-1)^2(t^2+1),&i=1.
  \end{cases}
\]
Thus, over $\Q$,
\[
  \Lambda\otimes\Q=W\oplus W',
\]
where $W$ is the two-dimensional fixed subspace of $L$ and $L|_{W'}$ is the primitive order-$\mathfrak{d}_i$ part. The space of invariant holomorphic $1$-forms on $A$ is one-dimensional and comes from the $(1,0)$-part of $W_{\C}$, so the Albanese elliptic factor of any quotient by a group acting trivially on $W$ has period lattice determined by the projection of $\Lambda$ to $W$.

For $i=0,1$, the fixed lattice $\Lambda^{A_i}=\Lambda\cap W$ is
\[
  \Lambda^{A_0}=\Z\delta\oplus\Z u_0,\qquad
  \Lambda^{A_1}=\Z\delta\oplus\Z u_1.
\]
However, the period lattice of the invariant holomorphic form on $A$ is the projection of $\Lambda$ to $W$, not merely $\Lambda\cap W$. For finite order $L$, the projection is given by the averaging operator
\[
  P=\frac1{\mathfrak{d}_i}\sum_{k=0}^{\mathfrak{d}_i-1}L^k,
\]
and a direct calculation gives
\[
  P(\Lambda)=
  \begin{cases}
    \Z(\delta/3)\oplus\Z u_0,&i=0,\\[1mm]
    \Z(\delta/2)\oplus\Z u_1,&i=1.
  \end{cases}
\]
We record the calculation explicitly. For \(i=0\), using \(u_0=d+2a+2b\),
\[
  A_0a=-\delta-a+b,\quad A_0^2a=-b,\quad
  A_0b=-a,\quad A_0^2b=\delta+a-b,
\]
and therefore
\[
  P(a)=-\delta/3,\qquad P(b)=\delta/3,\qquad P(d)=u_0;
\]
together with \(P(\delta)=\delta\), this gives \(P(\Lambda)=\Z(\delta/3)\oplus\Z u_0\). For \(i=1\), using \(u_1=d+3a+3b\),
\[
  A_1a=-b,\quad A_1^2a=-\delta-a,\quad A_1^3a=-\delta+b,\quad
  A_1b=\delta+a,
\]
so that
\[
  P(a)=-\delta/2,\qquad P(b)=\delta/2,\qquad P(d)=u_1,
\]
and similarly \(P(\Lambda)=\Z(\delta/2)\oplus\Z u_1\).
Set
\[
  l_0:=3,\qquad l_1:=2,\qquad
  \varepsilon_i:=\frac{\delta}{l_i},\qquad
  L_i:=\Z\varepsilon_i\oplus\Z u_i.
\]

Before the logarithmic transformation, the central reference elliptic factor has period lattice $L_i=\Z\varepsilon_i\oplus\Z u_i$. The cycle $\delta=l_i\varepsilon_i$ is the circle class in the original $\C^\times$-fibre and has constant period under the invariant differential; the cycle $u_i$ maps to $1$ under $\psi$, hence is the cycle of the $\Z$-quotient generator and carries the logarithmic period as the Engel parameter varies.

\begin{proposition}[Periods of the quotient generator and the reference curve]\label{prop:prelog}
For each $i\in\{0,1\}$ there is a holomorphic function $\psi_i$ on a neighbourhood of \(u=0\) such that the period of the quotient-generator cycle $u_i$, for the invariant differential normalized by $\alpha(\delta)=1$, is
\[
  \widehat\tau_i(u)=\frac{\log u}{2\pi\sqrt{-1}}+\psi_i(u),
\]
and analytic continuation around \(u=0\) sends \(\widehat\tau_i\mapsto\widehat\tau_i+1\). Consequently
\[
  \widehat q_i(u):=e^{2\pi\sqrt{-1}\widehat\tau_i(u)}
  =u\,e^{2\pi\sqrt{-1}\psi_i(u)}
\]
is single-valued and holomorphic on the disc with a simple zero at $u=0$. Since $\alpha(\varepsilon_i)=1/l_i$, the reference lattice $\alpha(L_i)$ becomes $\Z+\Z\tau_i$ after homothety by $l_i$, where
\[
  \tau_i(u):=l_i\widehat\tau_i(u)=\frac{l_i\log u}{2\pi\sqrt{-1}}+l_i\psi_i(u).
\]
The reference curve admits the Tate presentation
\begin{equation}\label{eq:prelog}
  E_i^{(0)}(u)\cong\C^\times/\langle q_i^{(0)}(u)\rangle,
  \qquad
  q_i^{(0)}(u)=e^{2\pi\sqrt{-1}\tau_i(u)}
  =(\widehat q_i(u))^{l_i},
  \qquad
  q_i^{(0)}(u)=c_i u^{l_i}+O(u^{l_i+1}),
\end{equation}
where $c_i:=e^{2\pi\sqrt{-1}l_i\psi_i(0)}\in\C^\times$. In particular, $q_i^{(0)}$ has vanishing order $l_i$ at $u=0$, so the reference curve has Kodaira type $I_{l_i}$.
\end{proposition}

\begin{proof}
Let $M^\times$ be the noncompact torus bundle of \cite{Eng26}, with multiplicative coordinate $w$ on its $\C^\times$-fibre. The holomorphic $1$-form $d\log w/(2\pi\sqrt{-1})$ is invariant under the linearized $\Z$-action: the reference section $\phi$ of \cite[Corollary~2.2]{Eng26} is an isomorphism away from the fibre over $\infty$, hence restricts to a nonzero constant on each smooth elliptic fibre, so its logarithmic differential vanishes along the fibres. Its integral over the circle class $\delta$ of the original $\C^\times$-fibre is $1$; thus $\alpha(\delta)=1$ in the normalization above.

Here $u$ is the Engel parameter, not the local base coordinate $\lambda$ introduced above. The generator of the original $\Z$-quotient covers the translation by $6P$ and multiplies $w$ by $u\phi$; hence on $\log w$ it acts by adding
\[
  \log u+\log\phi(x).
\]
Choose a local holomorphic trivialization of the smooth reduction chart over $p_i$ from \cite[Proposition~3.1 and Corollary~3.3]{Eng26}, and evaluate $\phi$ at a holomorphic local section $x=x(u)$ of this chart. Since $\phi$ has no zero away from the fibre over $\infty$, the function $x\mapsto\phi(x)$ is a holomorphic unit near $p_i$, and therefore $u\mapsto\log\phi(x(u))$ extends holomorphically to a disc. Integrating $d\log w/(2\pi\sqrt{-1})$ over the cycle corresponding to the quotient generator gives the period
\[
  \widehat\tau_i(u)=\frac{1}{2\pi\sqrt{-1}}\bigl(\log u+\log\phi(x(u))\bigr)+\rho_i^{(0)}(u),
\]
where $\rho_i^{(0)}$ is the holomorphic period coming from the choice of origin of the torus fibre. Hence
\[
  \widehat\tau_i(u)=\frac{\log u}{2\pi\sqrt{-1}}+\psi_i(u),
  \qquad
  \psi_i(u):=\frac{1}{2\pi\sqrt{-1}}\log\phi(x(u))+\rho_i^{(0)}(u),
\]
and $\psi_i$ extends holomorphically across $u=0$. The cycle in question maps to $1$ under the quotient covector $\psi$ of Lemma~\ref{lem:monodromy}; it is the class $u_i$, not the circle class $\delta$. Under a loop around $u=0$ in the Engel parameter, replacing $\log u$ by $\log u+2\pi\sqrt{-1}$ gives
\[
  \widehat\tau_i\longmapsto\widehat\tau_i+1.
\]
Since $\delta=l_i\varepsilon_i$, the lattice $\alpha(L_i)$ is generated by $\alpha(\varepsilon_i)=1/l_i$ and $\alpha(u_i)=\widehat\tau_i$. Multiplication by $l_i$ gives the homothetic lattice $\Z+\Z\tau_i$ with $\tau_i=l_i\widehat\tau_i$, so the Tate parameter of the reference curve is
\[
  q_i^{(0)}=e^{2\pi\sqrt{-1}\tau_i}
  =\bigl(e^{2\pi\sqrt{-1}\widehat\tau_i}\bigr)^{l_i},
\]
which is single-valued and vanishes to order $l_i$ at $u=0$. This yields \eqref{eq:prelog} with $c_i=e^{2\pi\sqrt{-1}l_i\psi_i(0)}$. We put \(\widetilde c_i(u):=q_i^{(0)}(u)/u^{l_i}=c_i+O(u)\), a holomorphic unit near \(u=0\). The constant $c_i$ depends on the choice of local trivialization; the function $q_i^{(0)}$ itself is single-valued in $u$.
\end{proof}

Let $\widetilde\pi_u:\widetilde\Delta_u^*\to\Delta_u^*$ denote the logarithmic universal cover of the punctured Engel disc, with local coordinate $t_u$ satisfying $u=\exp(2\pi\sqrt{-1}\,t_u)$. By \cite[Section~4]{KLMV26}, the period matrix of Engel's construction is holomorphic on $\widetilde\Delta_u^*$. Since $\gcd(n_i,m_i)=1$, the group $\Gamma_i$ acts freely, so the quotient $B_i(\widetilde u)=A(\widetilde u)/\Gamma_i$ and its Albanese elliptic curve are smooth on $\widetilde\Delta_u^*$. We record the two elliptic models attached to this local system.

\begin{definition}[Reference curve and framed Albanese model]\label{def:markedobjects}
Let $\widetilde u\in\widetilde\Delta_u^*$ and let $\tau_i(\widetilde u)$ be a branch of the period defined in \eqref{eq:prelog}, with $q_i^{(0)}=e^{2\pi\sqrt{-1}\tau_i}$.
\begin{enumerate}[label=(\roman*)]
  \item Relative to the fixed trivialization $\mathfrak t_i$, the \emph{reference elliptic curve} is
  \[
    E_i^{(0)}(\widetilde u):=\mathbb C/(\mathbb Z+\mathbb Z\tau_i(\widetilde u)).
  \]
  Its period lattice is invariant under analytic continuation $\tau_i\mapsto\tau_i+l_i$ around $u=0$, and hence $E_i^{(0)}$ is a single-valued Tate family over the punctured $u$-disc with Tate parameter $q_i^{(0)}(u)=u^{l_i}e^{2\pi\sqrt{-1}l_i\psi_i(u)}$ attached to $\mathfrak t_i$.
  \item The \emph{marked framed lattice} on the universal cover is
  \[
    \Lambda_i^{\mathrm{fr}}(\widetilde u)
    :=\mathbb Z+\mathbb Z\tau_i(\widetilde u)
    +\mathbb Z\,\frac{R_i+n_i\tau_i(\widetilde u)}{m_i},
    \qquad R_i=l_i\rho_i,
    \qquad
    \mathcal E_i^{\mathrm{fr}}(\widetilde u)
    :=\mathbb C/\Lambda_i^{\mathrm{fr}}(\widetilde u).
  \]
  The presentations \eqref{eq:framed} and \eqref{eq:Alb} are assertions on this marked cover; they are not asserted to be single-valued over $\Delta_u^*$.
\end{enumerate}
\end{definition}

By the period-lattice calculation below (see \eqref{eq:Alb}), for every $\widetilde u\in\widetilde\Delta_u^*$, the fibre of $\mathcal E_i^{\mathrm{fr}}(\widetilde u)$ is isomorphic to the Albanese elliptic curve of the smooth reduced fibre $B_i(\widetilde u)$ on the chosen branch. This is an identification of fibres; it is not asserted to glue to an isomorphism of families over the full punctured $u$-disc. The discrepancy between this marked model and the single-valued reference curve is quantified in Proposition~\ref{prop:descentframed} of Section~\ref{sec:tate}.

\begin{definition}[Global presentations and marked trivializations]\label{def:globalpresentation}
Fix \(i\in\{0,1\}\) and let \(S\subset\Delta_u^*\) be a connected open subset; in the applications in Section~\ref{sec:tate}, \(S\) is either \(\Delta_u^*\) itself, a simply connected sector, or the punctured disc \(\Delta_v^*\) of a cyclic cover \(u=v^k\). Let \(\mathcal H_i\to S\) denote the restriction of the Gauss--Manin local system of the central torus family, with the monodromy described in Lemma~\ref{lem:monodromyW}. A \emph{holomorphic presentation} of the reduced bielliptic fibres (or simply a \emph{presentation}) over \(S\) consists of the following data:
\begin{enumerate}[label=(\alph*),leftmargin=2.4em]
  \item a holomorphic family \(\mathcal B_i\to S\) of smooth reduced bielliptic fibres whose Gauss--Manin local system is identified with \(\mathcal H_i|_S\) compatibly with the quotient construction;
  \item a holomorphic section \(a_i^{\mathrm{glob}}\) of \(\mathcal H_i\otimes\mathbb Q\) over \(S\), representing the logarithmic-transformation class, such that on the universal cover of \(S\) the Albanese elliptic family of \(\mathcal B_i\) is identified, in the sense of \eqref{eq:Alb}, with the quotient of the reference elliptic family by the class of \(a_i^{\mathrm{glob}}\).
\end{enumerate}
Two presentations over \(S\) are considered equal if their families are isomorphic and the isomorphisms are compatible with the identifications of the Gauss--Manin local systems and of the torsion sections. A presentation over \(S=\Delta_u^*\) is called a \emph{global presentation}.

A \emph{holomorphic trivialization} of a presentation over \(S\) is a holomorphic trivialization of the local system \(\mathcal H_i\otimes\mathbb Q\) over \(S\); it represents \(a_i^{\mathrm{glob}}\) by a holomorphic vector-valued function \(u\mapsto a_i(u)\in\Lambda\otimes\mathbb Q\). The trivialization is \emph{Gauss--Manin flat} if its sections are horizontal for \(\mathcal H_i\otimes\mathbb Q\). A presentation \emph{specializes on a sector} \(U\subset S\) to the constant-coordinate fixed-data model of \eqref{eq:framed} if, after choosing a branch of \(\log u\) on \(U\) and the marked period basis used in Definition~\ref{def:markedobjects}, its trivialization and torsion section coincide on \(U\) with the constant vector \(a_i=(\rho_i\delta+n_i u_i)/m_i\).
\end{definition}

\begin{remark}\label{rem:presentationformal}
Definition~\ref{def:globalpresentation} separates the data intrinsically needed to obtain a global family from the choice of a holomorphic trivialization. In particular, the constant-coordinate model is a marked presentation on a sector with the constant section \(a_i\); whether it defines a presentation over all of \(\Delta_u^*\) or over a cyclic cover is the descent question treated in Definition~\ref{def:descent} and Proposition~\ref{prop:descentframed}. By contrast, a general global presentation may have a nonconstant holomorphic section \(a_i(u)\); its restriction to a sector is always identifiable with the fixed-data model at a chosen point, but the identification need not be compatible with analytic continuation.
\end{remark}

\subsection{The effect of the torsion translation}\label{subsec:torsiontranslation}

In this subsection we define the reduced bielliptic fibre as a quotient by the torsion translation, identify its Albanese elliptic factor, and compute the monodromy of the marked period lattice. These results will be used in Section~\ref{sec:tate} to obtain the framed Tate parameter, its minimal cyclic cover, and the descent and globalization criteria. We now define the quotient central fibre precisely. Fix an admissible value of the Engel parameter \(u\ne0\), and let \(A=A(u)\) be the central smooth torus of the full family \(\mathcal T_i\to\Delta_\sigma\) over the covering \(\lambda=\sigma^{m_i}\). Since \(a_i\in (1/m_i)\Lambda^{A_i}\subset W\otimes\mathbb Q\), the element \(a_i\) is fixed by \(L\). Therefore
\[
  \gamma_i^k=(t_{a_i}\circ L)^k=t_{k a_i}\circ L^k.
\]
The order of \(L\) is \(\mathfrak{d}_i\), and \(\mathfrak{d}_i\mid m_i\). Hence \(\gamma_i^k\) is the identity on \(A\) if and only if \(\mathfrak{d}_i\mid k\) and \(k a_i\in\Lambda\). Because \(\gcd(n_i,m_i)=1\), the condition \(k a_i\in\Lambda\) forces \(m_i\mid k\): indeed, looking at the \(u_i\)-coefficient of \(k a_i=(k\rho_i\delta+k n_i u_i)/m_i\), integrality requires \(m_i\mid k n_i\), hence \(m_i\mid k\). Thus \(\gamma_i\) has exact order \(m_i\). The assumption \(\gcd(n_i,m_i)=1\) also guarantees that the cyclic group \(\Gamma_i:=\langle\gamma_i\rangle\) acts freely on \(A\), so the quotient is smooth \cite[Proposition~2.3]{Via26log}. We set
\[
  B_i(u):=A(u)/\Gamma_i,
  \qquad
  \Gamma_i=\langle\gamma_i\rangle,
  \qquad
  \gamma_i=t_{a_i}\circ L.
\]
This is the reduced bielliptic fibre over \(p_i\) in \(X_{3r,a_0,4s,a_1}(u)\); the full covering \(\lambda=\sigma^{m_i}\) and the gluing translation of \cite[Proposition~2.3]{Via26log} absorb the choice of branch of \(z=\lambda^{1/\mathfrak{d}_i}\). On the logarithmic universal cover we write \(B_i(\widetilde u):=A(\widetilde u)/\Gamma_i\); the deck transformation acts on its period lattice by the monodromy of Lemma~\ref{lem:monodromyW}. Descent to \(\Delta_u^*\) is governed by Proposition~\ref{prop:descentframed} and Remark~\ref{rem:descentmodel}. In the calculations of Section~\ref{sec:tate}, \(B_i(u)\) and \(A(u)\) are shorthand for a chosen branch, not an assertion of descent.

Let us prove the Albanese identification. Let \(\alpha\) be the translation-invariant holomorphic $1$-form on $A$ which induces the elliptic quotient corresponding to \(W\), normalized by \(\alpha(\delta)=1\) (so \(\alpha(\varepsilon_i)=1/l_i\) and \(\alpha(u_i)=\widehat\tau_i\)). Its period lattice over \(H_1(A,\mathbb Z)=\Lambda\) is the projection \(P(\Lambda)=L_i=\mathbb Z\varepsilon_i\oplus\mathbb Z u_i\) from the calculation above, and \(L^*\alpha=\alpha\), because \(L\) acts trivially on \(W\). Translation by \(a_i\) also leaves \(\alpha\) invariant. A loop in \(B_i(u)=A/\Gamma_i\) lifts to a path in \(A\) from a point \(x\) to \(\gamma_i^k(x)\) for some \(k\in\mathbb Z\). Since \(\gamma_i^k=t_{k a_i}\circ L^k\) and \(L^*\alpha=\alpha\), the integral of \(\alpha\) over such a lift is congruent modulo \(\alpha(L_i)\) to
\[
  \int_x^{\gamma_i^k(x)}\alpha
  \equiv k\,\alpha(a_i)\pmod{\alpha(L_i)}.
\]
Consequently the period group of the Albanese of \(B_i(u)\) is generated by \(\alpha(L_i)\) and the single vector
\[
  \alpha(a_i)=\frac{\rho_i+n_i\widehat\tau_i}{m_i}
  =\frac{l_i\rho_i+n_i(l_i\widehat\tau_i)}{l_i m_i}
  =\frac{R_i+n_i\tau_i}{l_i m_i},
  \qquad R_i:=l_i\rho_i.
\]
After the homothety by \(l_i\) used to normalize \(E_i^{(0)}(u)=\mathbb C/(\mathbb Z+\mathbb Z\tau_i)\), the Albanese period lattice is
\[
  \mathbb Z+\mathbb Z\tau_i+\mathbb Z\frac{R_i+n_i\tau_i}{m_i}.
\]
For this fixed choice of branch and period marking (and only for this choice), the quotient of \(E_i^{(0)}(u)\) by the subgroup generated by the class of \(a_i\) has exactly the same period lattice. Hence, as complex tori for a fixed branch,
\begin{equation}\label{eq:Alb}
  \operatorname{Alb}(B_i(u))
  \cong E_i^{(0)}(u)/\langle a_i\rangle ,
\end{equation}
where the class of \(a_i\) in the normalized coordinate of \(E_i^{(0)}\) is \((R_i+n_i\tau_i)/m_i\). Moreover, \(a_i\) has exact order \(m_i\) in \(E_i^{(0)}(u)\): if \(k a_i\in\mathbb Z+\mathbb Z\tau_i\), comparison of the \(\tau_i\)-coefficient gives \(k n_i/m_i\in\mathbb Z\), hence \(m_i\mid k\) because \(\gcd(n_i,m_i)=1\). Thus on a chosen branch the natural quotient isogeny \(E_i^{(0)}(u)\to E_i^{(0)}(u)/\langle a_i\rangle\) has degree \(m_i\). In particular, the torsion vector \(a_i\) cannot be absorbed into the gluing map: it changes the elliptic factor by an isogeny of degree \(m_i\).

\begin{lemma}[Monodromy of the marked period lattice]\label{lem:monodromyW}
On the \(W\)-part of \(\Lambda\) the monodromy around \(u=0\) sends \(\widehat\tau_i\mapsto\widehat\tau_i+1\); since \(\alpha(\delta)=1\), it fixes \(\delta\) (and hence \(\varepsilon_i=\delta/l_i\)) and sends \(u_i\) to \(u_i+\delta\), so
\[
  T_i\delta=\delta,\qquad T_i u_i=u_i+\delta=u_i+l_i\varepsilon_i.
\]
Equivalently, in the normalized reference period \(\tau_i=l_i\widehat\tau_i\) one has \(\tau_i\mapsto\tau_i+l_i\). This extends to an integral automorphism of \(\Lambda\) commuting with \(L\): one may take
\[
  T_i=I+N,\qquad N(v):=\psi(v)\delta,
\]
where \(\psi=d^\vee\) is the monodromy-invariant covector of Lemma~\ref{lem:monodromy}. In the basis \((\delta,a,b,d)\), the matrix of \(N\) has the single nonzero entry \(N_{14}=1\), so \(N^2=0\), \(N\delta=0\), \(N u_i=\delta\), and \(N\) commutes with every \(A_j\), in particular with \(L=A_i\). The choice of extension to the complement of \(W\) is irrelevant for the computation of \(T_i(a_i)\). Then
\[
  T_i(a_i)=a_i+\frac{n_i}{m_i}\delta
  =a_i+\frac{n_i}{N_i}\varepsilon_i,
  \qquad N_i:=\frac{m_i}{l_i},
\]
so the coordinates of the torsion class are branch-dependent (the \(\varepsilon_i\)-coefficient changes by \(n_i/N_i\), while the \(u_i\)-coefficient is unchanged). In particular, the presentation \eqref{eq:Alb} is an equality of fibres on a fixed branch; it extends as an isomorphism of families over the full punctured \(u\)-disc precisely when one loop preserves the marked lattice. This condition is equivalent to \(N_i=1\), as shown in Section~\ref{sec:tate}. This monodromy is also responsible for the shift of the marked lattice analyzed there.
\end{lemma}

\begin{proof}
On the \(W\)-part the period of \(\varepsilon_i\) is \(1/l_i\) and the period of \(u_i\) is \(\widehat\tau_i\). Analytic continuation replaces \(\widehat\tau_i\) by \(\widehat\tau_i+1=\alpha(u_i)+\alpha(\delta)=\alpha(u_i+\delta)\) while fixing \(\varepsilon_i\). Hence \(T_i u_i=u_i+\delta\) and \(T_i\delta=\delta\). Since \(\delta\) is fixed by all \(A_j\) and \(\psi\) is invariant, \(N=\delta\otimes\psi\) commutes with every \(A_j\); moreover \(N^2(v)=\psi(\delta)\psi(v)\delta=0\) because \(\psi(\delta)=0\), \(N\delta=0\), and \(N u_i=\psi(u_i)\delta=\delta\). Thus \(T_i=I+N\in\mathrm{GL}_4(\mathbb Z)\) extends integrally and commutes with \(L\). Finally
\[
  T_i(a_i)=a_i+\frac{\rho_iN\delta+n_iN u_i}{m_i}
  =a_i+\frac{n_i\delta}{m_i}
  =a_i+\frac{n_i}{N_i}\varepsilon_i,
\]
which proves the asserted shift.
\end{proof}

\section{The canonical bundle and all plurigenera}\label{sec:canonical}

In this section we prove the exact canonical-bundle identity for the threefolds \(X\), derive all plurigenera and anti-plurigenera, determine the torsion order in Kodaira dimension zero, and identify the minimal canonical descent exponent and Iitaka fibrations. These are the global invariants of the constructed threefolds and are used in the concluding discussion of Section~\ref{sec:conclusions}. Throughout this section we use the notation, conventions, and inputs recalled in Section~\ref{sec:prelim}, in particular Inputs~\ref{inp:monodromy}--\ref{inp:power}.

\subsection{Local canonical characters and the exact canonical bundle}

In this subsection we compute the local canonical characters at the two multiple fibres and prove the exact canonical-bundle formula. This formula is the input for the plurigenera, torsion-order, and descent results in Subsections~\ref{subsec:torsionorder}--\ref{subsec:minimaldescent}. We first record the extension property at the singular fibre over $\infty$ that will be used below.

\begin{lemma}[Extension at infinity]\label{lem:infty}
There is a neighbourhood \(N_\infty\) of the fibre \(f^{-1}(\infty)\) and a nowhere-vanishing holomorphic section \(\omega_\infty\in H^0(N_\infty,K_{X/\Pj^1})\) whose restriction to every smooth fibre near \(\infty\) is the translation-invariant holomorphic $2$-form. In particular, \(\omega_\infty\) is a local generator of
\[
K_{X/\Pj^1}=K_X\otimes f^*\mathcal O_{\Pj^1}(2),
\]
and its restriction to the scheme-theoretic fibre over \(\infty\) is nowhere vanishing.
\end{lemma}

\begin{proof}
Granting Input~\ref{inp:toric}, we use the toric charts of the hexagonal degeneration at infinity from
\cite[Section~4]{KLMV26} (see also \cite[Section~6]{KLMV26} and \cite{KKMS73} for the general toric-embedding construction). In a chart
around a triple point of the fibre \(W:=f^{-1}(\infty)\), the threefold \(X\)
is smooth with local coordinates \((\xi,\eta,z)\) and
\[
  f(\xi,\eta,z)=\xi\eta z.
\]
On the dense torus \(\xi\eta z\ne0\), the translation-invariant holomorphic
\(2\)-form on the fibres is, up to a nonzero constant,
\[
  \omega^{\mathrm{sm}}
  =\frac{1}{(2\pi\sqrt{-1})^2}\,\frac{d\xi}{\xi}\wedge\frac{d\eta}{\eta}.
\]
Indeed, on a fibre \(f=t\), we have \(d\log\xi+d\log\eta+d\log z=0\), so this
is equivalently \(d\log\eta\wedge d\log z\) or \(d\log z\wedge d\log\xi\).

Consider a smooth point of \(W\) lying on the component \(\{\xi=0\}\) away
from the double and triple loci, so that \(\eta,z\ne0\). At such a point
\(f\) is a submersion and \((\eta,z)\) are local coordinates along the fibre;
a local frame of \(K_{X/\mathbb P^1}\) is \(d\eta\wedge dz\). Moreover,
\[
  \omega^{\mathrm{sm}}
  =\frac{1}{(2\pi\sqrt{-1})^2\,\eta z}\,d\eta\wedge dz.
\]
Since \(\eta z\ne0\), this is a holomorphic nowhere-vanishing multiple of
the local frame. The same calculation applies at smooth points of the other
coordinate components \(\{\eta=0\}\) and \(\{z=0\}\), and on every toric
chart of the filling. The triangular toric charts cover the smooth locus of
the central fibre, and on overlaps the local expression of
\(\omega^{\mathrm{sm}}\) changes only by a nowhere-vanishing holomorphic
unit.

The complement of these charts in \(W\) is contained in the double and triple
loci. In the above chart it is the union of the coordinate axes
\(\{\eta=z=0\}\cup\{\xi=z=0\}\cup\{\xi=\eta=0\}\), which is precisely the
critical locus of \(f\) and has codimension at least two in the smooth
threefold \(X\). Thus \(\omega^{\mathrm{sm}}\) is defined as a holomorphic
section of \(K_{X/\mathbb P^1}\) on a neighbourhood of \(f^{-1}(\infty)\)
minus a closed subset of codimension at least two. By Hartogs' extension
theorem for sections of holomorphic line bundles, it extends holomorphically
across this subset, giving
\[
  \omega_\infty\in H^0(N_\infty,K_{X/\mathbb P^1}).
\]
At every point of the dense locus described above, \(\omega_\infty\) is
nowhere vanishing. Its zero locus, if nonempty, would therefore be supported
in codimension at least two; but the zero locus of a nonzero holomorphic
section of a line bundle is a Cartier divisor, hence pure of codimension
one. Consequently the zero locus is empty and \(\omega_\infty\) is nowhere
vanishing on \(N_\infty\), including on the scheme-theoretic fibre over
\(\infty\).

Finally, on every smooth fibre \(X_t=f^{-1}(t)\) near \(\infty\), the space
\(H^0(X_t,K_{X_t})\) is one-dimensional and consists of
translation-invariant forms, because every holomorphic \(2\)-form on an
abelian surface is translation-invariant. Hence
\(\omega_\infty|_{X_t}\) is a nonzero scalar multiple of the
translation-invariant \(2\)-form. This proves all assertions.
\end{proof}

Before using pullbacks of line bundles on the base, we record the following elementary fact.

\begin{lemma}[Pullback from the base]\label{lem:pullback}
The morphism $f\colon X\to\Pj^1$ is proper and surjective with connected fibres. Consequently
\[
  f_*\mathcal O_X\simeq\mathcal O_{\Pj^1},
\]
and for every $k\in\mathbb Z$,
\[
  H^0\bigl(X,f^*\mathcal O_{\Pj^1}(k)\bigr)
  \simeq H^0\bigl(\Pj^1,\mathcal O_{\Pj^1}(k)\bigr).
\]
In particular, if $f^*\mathcal O_{\Pj^1}(k)\simeq\mathcal O_X$, then $k=0$; more generally,
\[
  f^*\mathcal O_{\Pj^1}(k)\simeq f^*\mathcal O_{\Pj^1}(k')
  \quad\Longrightarrow\quad k=k'.
\]
\end{lemma}

\begin{proof}
The smooth fibres are connected abelian surfaces. At the two multiple fibres the reduced fibre is the quotient of a connected torus by a finite group, hence is connected, and at infinity the toric fibre is connected by Input~\ref{inp:toric} (equivalently, by the toric charts recalled in Lemma~\ref{lem:infty}). Thus all fibres of the proper morphism $f$ are connected. By the Stein factorization (or by the theorem on formal functions and connectedness of fibres), $f_*\mathcal O_X\simeq\mathcal O_{\Pj^1}$. The projection formula then gives
\[
  f_*\bigl(f^*\mathcal O_{\Pj^1}(k)\bigr)
  \simeq f_*\mathcal O_X\otimes\mathcal O_{\Pj^1}(k)
  \simeq\mathcal O_{\Pj^1}(k),
\]
and taking global sections yields the displayed isomorphism. The assertions about triviality and equality of pullbacks follow immediately: if $f^*\mathcal O(k)\simeq\mathcal O_X$, then
\[
  \max\{k+1,0\}=h^0(X,f^*\mathcal O(k))=h^0(X,\mathcal O_X)=1,
\]
which forces $k=0$; applying this to $k-k'$ gives the second assertion.
\end{proof}

We now compute the contribution of the two multiple fibres to $K_X$.

\begin{lemma}\label{lem:characters}
Let $\kappa_0:=r-1$ and $\kappa_1:=3s-1$. Then
\[
  K_X\simeq f^*\mathcal O_{\Pj^1}(-1)\otimes
  \mathcal O_X\bigl(\kappa_0B_0+\kappa_1B_1\bigr).
\]
\end{lemma}

\begin{proof}
Near $B_i$, after the monodromy-trivializing base change, the family is a smooth abelian-surface fibration over a disc with coordinate $\sigma$, and the twisted quotient is the quotient by a free cyclic group of order $m_i$. Let $L$ denote the linear part of the generator on the tangent space of the abelian surface; since the translation part has trivial derivative, this is the same cyclic-symmetry endomorphism $L$ whose action on $\Lambda=H_1(A,\Z)$ is represented by $A_i$ in the basis $(\delta,a,b,d)$ (see Subsection~\ref{subsec:twofactors} and Lemma~\ref{lem:monodromy}). We fix once and for all the convention that the generator acts on $\sigma$ by
\[
  \sigma\longmapsto \zeta_{m_i}\sigma,
\]
Replacing the chosen generator by its inverse inverts simultaneously the action on $\sigma$, the action on $dz_1\wedge dz_2$, and the base differential $d\sigma$; the condition that a form $\sigma^{\kappa_i}dz_1\wedge dz_2\wedge d\sigma$ be invariant is therefore unchanged, so the invariant exponent $\kappa_i$ below is well defined independent of the choice of generator.

The determinant of $L$ on the holomorphic $2$-form is a primitive root of unity of order $3$ for $i=0$ and of order $4$ for $i=1$, but its exact value is not yet determined by the characteristic polynomial alone. Since $L$ is represented by $A_i$ on $\Lambda=H_1(A,\Z)$, the eigenvalues of $L$ on $H_1(A,\Z)\otimes\C$ are the eigenvalues of $A_i$. From
\[
  \det(tI-A_0)=(t-1)^2(t^2+t+1),\qquad
  \det(tI-A_1)=(t-1)^2(t^2+1),
\]
these eigenvalues are \(1,1,\zeta_3,\zeta_3^2\) for \(i=0\) and \(1,1,i,-i\) for \(i=1\). The characteristic polynomial alone does not determine which member of each complex-conjugate pair lies in \(H^{1,0}\); we keep all four possibilities below and exclude the incompatible ones only at the end of the proof using \eqref{eq:KLMV}.

Let \((\delta^\vee,a^\vee,b^\vee,d^\vee)\) be the basis of \(H^1\) dual to \((\delta,a,b,d)\), and write covectors as row vectors in this basis. The endomorphism $L$, represented by $A_i$ on $H_1$, acts on covectors by pullback, \(\varphi\mapsto\varphi A_i\). The invariant covector is
\[
  \psi=d^\vee=(0,0,0,1),
\]
as asserted in Lemma~\ref{lem:monodromy}.

Because $L$ (represented by \(A_i\)) has finite order (indeed \(A_0^3=A_1^4=I\)) and real integral entries, its action on the limiting Hodge filtration is semisimple, and the complex conjugate of the \(\lambda\)-eigenspace in \(H^{1,0}\) is the \(\bar\lambda\)-eigenspace in \(H^{0,1}\). The eigenvalue \(1\) therefore occurs with multiplicity one in \(H^{1,0}\) and multiplicity one in \(H^{0,1}\). The remaining eigenvalue on \(H^{1,0}\) is one of the two primitive complex-conjugate roots of the characteristic polynomial. Before invoking global information, both choices
\[
  \lambda_0\in\{\zeta_3,\zeta_3^2\},\qquad
  \lambda_1\in\{i,-i\}
\]
are therefore a priori possible. For reference, the left eigenvectors corresponding to the pair \((\zeta_3^2,i)\) are
\[
  \phi_0:=\left(0,1,1+\zeta_3^2,-\frac{6}{1-\zeta_3^2}\right),
  \qquad
  \phi_1:=\left(0,i,1,-\frac{6}{1-i}\right);
\]
the eigenvectors for the conjugate pair are obtained by complex conjugation.
(We note that the real invariant covector \(\psi\) is not itself a \((1,0)\)-form; the invariant line in \(H^{1,0}\) is a complex line in the complexification of the real invariant subspace and has eigenvalue \(1\). Only the eigenvalues, and not the choice of a vector in the invariant line, enter the determinant calculation below.)

We verify directly that \(\phi_0,\phi_1\) are eigenvectors for the indicated representatives. For \(A_0\), a row \((x,y,z,w)\) multiplied on the right by \(A_0\) equals
\[
  \bigl(x,\,-x-y+z,\,-y,\,2x+6y+w\bigr).
\]
Taking \(x=0\), \(y=1\) and \(z=1+\zeta_3^2\) gives \(z-y=\zeta_3^2\). Since \((\zeta_3^2)^2+\zeta_3^2+1=0\), we also have \(1+\zeta_3^2=-(\zeta_3^2)^{-1}\), and the fourth coordinate satisfies
\[
  6+w=6-\frac{6}{1-\zeta_3^2}
  =\frac{-6\zeta_3^2}{1-\zeta_3^2}
  =\zeta_3^2 w.
\]
Thus \(\phi_0A_0=\zeta_3^2\phi_0\). Similarly, for \(A_1\), multiplication on the right by \(A_1\) sends a row \((x,y,z,w)\) to
\[
  \bigl(x,\,-z,\,x+y,\,-3x+6z+w\bigr).
\]
For \((0,i,1,-6/(1-i))\) the second coordinate is \(-1=i\cdot i\), the third is \(i=i\cdot1\), and the fourth is
\[
  6-\frac{6}{1-i}
  =\frac{-6i}{1-i}
  =i\left(-\frac{6}{1-i}\right).
\]
Hence \(\phi_1A_1=i\phi_1\). The invariant covector satisfies \(\psi A_i=\psi\). Consequently, if the primitive eigenvalues on the limiting \(H^{1,0}\) are \(\lambda_0,\lambda_1\), then the eigenvalues on \(H^{1,0}\) are \(1,\lambda_0\) and \(1,\lambda_1\), respectively. Since \(H^{1,0}\cong H^0(A,\Omega_A^1)\) is two-dimensional, the determinant of \(L\) on \(H^{2,0}(A)=\Lambda^2H^{1,0}(A)\) is the product of these two eigenvalues:
\[
  \det L=
  \begin{cases}
    \lambda_0,&i=0,\\
    \lambda_1,&i=1.
  \end{cases}
\]

The choice between each primitive eigenvalue and its conjugate will be settled at the end of the proof below using \eqref{eq:KLMV}, so no external period normalization is needed at this point. We record the four resulting candidates. With the convention that the generator acts on \(\sigma\) by \(\zeta_{m_i}\), the two choices give
\[
\begin{array}{c|cc}
 & \lambda_0=\zeta_3^2 & \lambda_0=\zeta_3\\ \hline
 \kappa_0 & r-1 & 2r-1
\end{array},
\qquad
\begin{array}{c|cc}
 & \lambda_1=i & \lambda_1=-i\\ \hline
 \kappa_1 & 3s-1 & s-1.
\end{array}
\]
Indeed, for instance, $\eta_0=\zeta_{m_0}\lambda_0$, so the least nonnegative $\kappa_0$ satisfying $\eta_0\zeta_{m_0}^{\kappa_0}=1$ is $r-1$ if $\lambda_0=\zeta_3^2$, and $2r-1$ if $\lambda_0=\zeta_3$; the assertion for $\kappa_1$ is analogous. With the pair $\lambda_0=\zeta_3^2$, $\lambda_1=i$, raising the corresponding candidate bundle formula to the power $12rs$ produces the degree
\[
-12rs+\frac{12rs(r-1)}{3r}+\frac{12rs(3s-1)}{4s}
=rs-4s-3r=:d.
\]
The three other candidate pairs produce the following degrees:
\[
\begin{array}{c|cc}
 & \kappa_1=3s-1 & \kappa_1=s-1\\ \hline
 \kappa_0=r-1 & rs-4s-3r & -5rs-4s-3r\\
 \kappa_0=2r-1 & 5rs-4s-3r & -rs-4s-3r .
\end{array}
\]
We shall prove below that, for any admissible candidate pair, the residual bundle descends to $\mathbb P^1$; consequently its \(12rs\)-th power has degree divisible by \(12rs\). The differences between \(d\) and the three non-diagonal degrees are \(6rs,-4rs,2rs\), none of which is divisible by \(12rs\). Thus the three non-diagonal pairs are excluded by \eqref{eq:KLMV}, and the pair \((\kappa_0,\kappa_1)=(r-1,3s-1)\) is the only possible one. (Choosing the inverse generator replaces both eigenvalues by their inverses and leaves the invariant divisor class unchanged, as noted above.)

We now formalize the conditional candidate argument. Let $(\lambda_0,\lambda_1)$ be one of the four candidate pairs above, and let $(\kappa_0,\kappa_1)$ be the corresponding pair of integers in the displayed table. \emph{Under the hypothesis} that this pair is the actual pair of primitive eigenvalues on the limiting $H^{1,0}$-lines, one has $\det L=\lambda_i$, and the generator acts on the local canonical frame $dz_1\wedge dz_2\wedge d\sigma$ by the scalar
\[
  \eta_i=\zeta_{m_i}\lambda_i.
\]
If $\eta_i=\zeta_{m_i}^{c}$, let $\kappa_i$ be the least nonnegative integer satisfying $\kappa_i\equiv-c\pmod{m_i}$. Then the form
\[
  \sigma^{\kappa_i}dz_1\wedge dz_2\wedge d\sigma
\]
is invariant and descends to the quotient, and its divisor is $\kappa_iB_i$. These are precisely the values listed in the table above; in particular, for the diagonal pair $(\lambda_0,\lambda_1)=(\zeta_3^2,i)$ they are $\kappa_0=r-1$ and $\kappa_1=3s-1$.

For a candidate pair define the residual line bundle
\[
  R_\kappa:=K_X\otimes
  \mathcal O_X\bigl(-\kappa_0B_0-\kappa_1B_1\bigr)
  \otimes f^*\mathcal O_{\Pj^1}(1).
\]
We prove the following conditional assertion.

\medskip
\noindent\emph{Claim.} If $(\lambda_0,\lambda_1)$ is the actual pair of primitive eigenvalues on $H^{1,0}$, then
\begin{equation}\label{eq:candidate-descent}
  R_\kappa\simeq f^*\mathcal M_\kappa
\end{equation}
for some line bundle $\mathcal M_\kappa$ on $\Pj^1$.
\medskip

The proof of the claim is the local-frame calculation that follows; it uses only the invariant forms of the candidate pair and therefore will apply separately to each hypothetical pair.

For the proof of the claim, write \(R:=R_\kappa\). Let \(U:=\Pj^1\setminus\{0,1,\infty\}\). The fibres of \(f\) over \(U\) are smooth abelian surfaces. Their translation-invariant holomorphic \(2\)-forms form a holomorphic line bundle over \(U\), which is trivial over the noncompact Riemann surface \(U\); choose a nowhere-vanishing section \(\omega_{\mathrm{rel}}\) over \(f^{-1}(U)\). It is a section of
\[
  K_{X/\Pj^1}=K_X\otimes f^*\mathcal O_{\Pj^1}(2).
\]
Choose also a nowhere-vanishing frame \(s_{-1}\) of \(f^*\mathcal O_{\Pj^1}(-1)\) over \(f^{-1}(U)\). Then
\[
  D:=\omega_{\mathrm{rel}}\otimes s_{-1}
\]
is a nowhere-vanishing holomorphic section of
\[
  K_{X/\Pj^1}\otimes f^*\mathcal O_{\Pj^1}(-1)|_{f^{-1}(U)}
  =K_X\otimes f^*\mathcal O_{\Pj^1}(1)|_{f^{-1}(U)}
  =R_\kappa|_{f^{-1}(U)}.
\]

Near each finite multiple fibre \(B_i\), \(i=0,1\), work first on the full degree-\(m_i\) cover \(\pi_i\colon\widetilde N_i\to N_i\) over a disc around \(p_i\), on which the cyclic quotient is a free quotient by \(\mu_{m_i}\). Let \(\sigma\) be the cover coordinate with \(\pi_i^*t=\sigma^{m_i}\), where \(t\) is a local base coordinate at \(p_i\). On \(\widetilde N_i\) there is a relative translation-invariant holomorphic \(2\)-form \(\Omega_i^{\mathrm{rel}}\), defined up to a nowhere-vanishing holomorphic unit, and the invariant absolute \(3\)-form
\[
  \alpha_i:=\sigma^{\kappa_i}\Omega_i^{\mathrm{rel}}\wedge d\sigma
\]
is invariant under the cyclic generator by the calculation of \(\kappa_i\) above. Since \(\pi_i\) is étale, \(\alpha_i\) descends to a holomorphic \(3\)-form on \(N_i\). Its divisor is exactly \(\kappa_iB_i\): locally on \(\widetilde N_i\), \(d\sigma\) and \(\Omega_i^{\mathrm{rel}}\) are nonvanishing, so the pullback of the divisor is \(\kappa_i\{\sigma=0\}\), and \(\pi_i\) is étale. Consequently \(\alpha_i\) defines a nowhere-vanishing holomorphic section of
\[
  K_X\otimes\mathcal O_X(-\kappa_iB_i)
\]
over \(N_i\). Tensoring it with a nowhere-vanishing local frame of \(f^*\mathcal O_{\Pj^1}(1)\) near \(p_i\) gives a nowhere-vanishing holomorphic section \(\sigma_i\) of \(R=R_\kappa\) over a neighbourhood \(N_i\) of the whole reduced fibre \(B_i\). On each nearby smooth fibre, contraction with the base differential identifies this section, up to a nonzero scalar, with the translation-invariant holomorphic \(2\)-form. The local expressions glue because they are the descent of the single invariant form \(\alpha_i\) on the étale cover.

At the fibre over \(\infty\), by Lemma~\ref{lem:infty} the logarithmic relative \(2\)-form is a local generator of \(K_{X/\Pj^1}=K_X\otimes f^*\mathcal O_{\Pj^1}(2)\) over a neighbourhood \(N_\infty\) of the fibre. Multiplying it by the local generator \(w\) of
\[
f^*\mathcal O_{\Pj^1}(-\infty)\simeq f^*\mathcal O_{\Pj^1}(-1)
\]
gives a nowhere-vanishing holomorphic section
\[
\sigma_\infty\in H^0(N_\infty,R_\kappa),
\]
since
\[
K_{X/\Pj^1}\otimes f^*\mathcal O_{\Pj^1}(-1)
=K_X\otimes f^*\mathcal O_{\Pj^1}(1).
\]
By Lemma~\ref{lem:infty}, \(\sigma_\infty\) is translation-invariant on the nearby smooth fibres.

We now use the local frames \(D,\sigma_0,\sigma_1,\sigma_\infty\) to descend \(R_\kappa\) to the base. For \(p\in\{0,1,\infty\}\), choose a small disc \(\Delta_p\) around \(p\) such that the corresponding neighbourhood of the fibre \(N_p\) contains \(f^{-1}(\Delta_p)\), and such that \(\Delta_0,\Delta_1,\Delta_\infty\) are disjoint. On the overlap
\[
  f^{-1}(\Delta_p^*)\subset f^{-1}(U),
  \qquad \Delta_p^*:=\Delta_p\setminus\{p\},
\]
define
\[
  h_p:=\frac{\sigma_p}{D}
\]
(with \(\sigma_p:=\sigma_i\) for \(p=i\in\{0,1\}\)). Both numerator and denominator are nowhere-vanishing holomorphic sections of the same line bundle \(R_\kappa\) on the overlap, so their ratio is a nowhere-vanishing holomorphic function. On every smooth fibre \(T\subset f^{-1}(\Delta_p^*)\) it restricts to a holomorphic function on the compact connected torus \(T\), hence to a constant; therefore \(h_p\) is constant along each fibre and descends to a nowhere-vanishing holomorphic function, still denoted \(h_p\), on the punctured disc \(\Delta_p^*\).

Cover \(\Pj^1\) by \(U\) and the three disjoint discs \(\Delta_0,\Delta_1,\Delta_\infty\). On \(\Delta_p^*=\Delta_p\cap U\) we use the transition functions \(h_p=\sigma_p/D\) with the convention that the local frame \(e_p\) over \(\Delta_p\) and the local frame \(e_U\) over \(U\) satisfy \(e_p=h_pe_U\); thus one may take \(e_p=\sigma_p\) and \(e_U=D\). These transition functions are holomorphic and satisfy the cocycle condition automatically (all triple intersections involving two distinct discs are empty). They therefore define a holomorphic line bundle \(\mathcal M_\kappa\) on \(\Pj^1\). Pulling back the defining trivializations and transition functions gives an isomorphism
\[
  R_\kappa\simeq f^*\mathcal M_\kappa.
\]
This proves the Claim under the hypothesis that $(\lambda_0,\lambda_1)$ is the actual pair of primitive eigenvalues. Notice that no assertion about the extension of $h_p$ across the puncture is needed: the line bundle $\mathcal M_\kappa$ is defined using the punctured overlaps only.

We now justify the choice of the limiting \(H^{1,0}\)-eigenline, using Input~\ref{inp:power}. The actual pair is one of the four candidates in the table, and the Claim applies to whichever pair is actual. Raising the resulting isomorphism \eqref{eq:candidate-descent} to the power \(N=12rs\) and using \eqref{eq:KLMV} gives
\[
  f^*\bigl(\mathcal M_\kappa^{\otimes N}\bigr)
  \simeq R_\kappa^N
  \simeq f^*\mathcal O_{\Pj^1}(d-d_\kappa),
\]
where \(d_\kappa\) is the candidate degree displayed above. By Lemma~\ref{lem:pullback}, pullback is injective on isomorphism classes of line bundles on $\Pj^1$, so
\[
  \mathcal M_\kappa^{\otimes N}\simeq\mathcal O_{\Pj^1}(d-d_\kappa).
\]
Comparing degrees gives
\[
  d-d_\kappa=N\deg\mathcal M_\kappa,
\]
and in particular \(N\mid(d-d_\kappa)\). For the three non-diagonal pairs the differences are \(6rs,-4rs,2rs\), none divisible by \(12rs\). Hence those three pairs are impossible, and the only admissible pair is \((\kappa_0,\kappa_1)=(r-1,3s-1)\), corresponding to \(\lambda_0=\zeta_3^2\) and \(\lambda_1=i\).

For this selected pair, set
\[
  R:=R_\kappa=K_X\otimes
  \mathcal O_X\bigl(-(r-1)B_0-(3s-1)B_1\bigr)
  \otimes f^*\mathcal O_{\Pj^1}(1),
  \qquad \mathcal M:=\mathcal M_\kappa .
\]
Since \(d_\kappa=d\), the same calculation yields
\begin{equation}\label{eq:Rtorsion}
  R^{12rs}\simeq\mathcal O_X.
\end{equation}
Indeed, writing \(N=12rs\) and using
\(N(r-1)/m_0=4s(r-1)\) and \(N(3s-1)/m_1=3r(3s-1)\), one obtains directly
\[
  R^N\simeq
  f^*\mathcal O_{\Pj^1}\Bigl((rs-4s-3r)-4s(r-1)-3r(3s-1)+N\Bigr)
  \simeq\mathcal O_X,
\]
because the coefficient of \(rs\) in the displayed integer is \(1-4-9+12=0\), while the $s$- and $r$-terms cancel as well. Combining this with \eqref{eq:Rtorsion}, we get
\[
  f^*(\mathcal M^{\otimes 12rs})\simeq R^{12rs}\simeq\mathcal O_X.
\]
Write \(\mathcal M^{\otimes 12rs}\simeq\mathcal O_{\Pj^1}(k)\) for some \(k\in\Z\). By Lemma~\ref{lem:pullback}, the isomorphism \(f^*\mathcal O_{\Pj^1}(k)\simeq\mathcal O_X\) forces \(k=0\). Hence \(N\deg\mathcal M=0\), so \(\deg\mathcal M=0\), and therefore \(\mathcal M\simeq\mathcal O_{\Pj^1}\). Consequently
\[
  R\simeq\mathcal O_X,
\]
and therefore
\[
  K_X\simeq f^*\mathcal O_{\Pj^1}(-1)\otimes
  \mathcal O_X\bigl((r-1)B_0+(3s-1)B_1\bigr),
\]
as claimed.
\end{proof}

\begin{remark}[Comparison with \cite{KLMV26}]\label{rem:KLMVcomparison}
The determinant-line calculation of \cite{KLMV26} already contains a substantial part of the local calculation above. In \cite{KLMV26} the authors introduce the orbifold root-stack factorization $X\xrightarrow{g}\mathcal B\xrightarrow{\pi}\mathbb P^1$, prove the canonical-bundle identity $K_X=g^*(K_{\mathcal B}\otimes L)$ (with $L$ the determinant line of the rank-two direct image of relative logarithmic one-forms), compute its restriction at the two stacky points, and obtain the character data there: equivalently, in the orbifold Picard group they record
\[
  L=\mathrm{baseH}^{-1}(rQ_1+3sQ_2),\qquad
  K_{\mathcal B}=\mathrm{baseH}^{-2}\bigl((3r-1)Q_1+(4s-1)Q_2\bigr),
\]
and hence the fractional expression $K_X=M_{d/(12rs)}$ and the power formula $K_X^{12rs}\simeq f^*\mathcal O_{\mathbb P^1}(d)$ of their Corollary~13. In the multiplicities $(3,4)$ they also record the exact formula $K_X\simeq\mathcal O_X(-2B_1)$ (since $B_1$ is their $S_4$).

What is added in Lemma~\ref{lem:characters} is the explicit integral divisor form on the threefold,
\[
  K_X\simeq f^*\mathcal O_{\mathbb P^1}(-1)\otimes
  \mathcal O_X\bigl((r-1)B_0+(3s-1)B_1\bigr),
\]
obtained by unpacking the orbifold characters into the reduced-fibre divisors using $m_iB_i=f^*(p_i)$, together with the self-contained local eigenline selection. The extension is not merely a restatement of the power formula: from this exact integral formula we derive in Theorem~\ref{thm:plurigenera} and Corollaries~\ref{cor:antiplurigenera}--\ref{cor:canonicalgrowth} the plurigenera at every index, all anti-plurigenera, the exact torsion order when $\kappa(X)=0$, the minimal canonical descent exponent, and the Iitaka fibrations; \cite{KLMV26} only draws Kodaira-dimension and asymptotic consequences on multiples of $12rs$ from the power formula.
\end{remark}

For later use we record the standard pushforward formula for the line bundles attached to a multiple fibre.

\begin{lemma}\label{lem:pushforward}
Let $B$ be a reduced fibre of $f$ over $p\in\Pj^1$ with $mB=f^*(p)$, and let $c\in\Z$. Then, locally near $p$,
\[
  f_*\mathcal O_X(cB)\simeq
  \mathcal O_{\Pj^1}\Bigl(\Big\lfloor\frac{c}{m}\Big\rfloor p\Bigr).
\]
In particular, if the only multiple fibres are $B_0,B_1$ over $p_0=0$ and $p_1=1$ with multiplicities $m_0,m_1$, then
\[
  f_*\mathcal O_X(c_0B_0+c_1B_1)\simeq
  \mathcal O_{\Pj^1}\Bigl(
  \Big\lfloor\frac{c_0}{m_0}\Big\rfloor p_0+
  \Big\lfloor\frac{c_1}{m_1}\Big\rfloor p_1\Bigr).
\]
\end{lemma}

\begin{proof}
Since \(f\) is proper and surjective with connected fibres, \(f_*\mathcal O_X(cB)\) is a coherent torsion-free sheaf of rank one on the smooth curve \(\Pj^1\); by the structure theorem for finitely generated torsion-free modules over a discrete valuation ring, it is locally free of rank one, hence a line bundle. Away from \(p\), the fibre \(B\) is disjoint from \(f^{-1}(t)\) for \(t\neq p\), so the degree is concentrated at \(p\). Choose a local base coordinate \(t\) at \(p\). Then \(f^*t\) is a section of \(f^*\mathcal O_{\Pj^1}(p)\) whose divisor is \(mB\), and hence
\[
  \operatorname{ord}_B(f^*t)=m.
\]
On the punctured disc \(t\neq0\), every local section of \(\mathcal O_X(cB)\) restricts to a holomorphic function on each smooth compact connected fibre and is therefore constant along fibres; because the smooth fibres are compact and connected, restriction to the generic smooth fibre determines the section and shows that every section over a smaller punctured disc is the pullback of a holomorphic function \(h(t)\) on that punctured disc (which is meromorphic at \(0\) once the bound below is imposed). The condition for it to extend as a section of \(\mathcal O_X(cB)\) near \(B\) is
\[
  \operatorname{ord}_B(h\circ f)\ge -c,
\]
i.e.
\[
  m\,\operatorname{ord}_{t=0}(h)\ge -c.
\]
Thus \(\operatorname{ord}_{t=0}(h)\ge\left\lceil -c/m\right\rceil=-\left\lfloor c/m\right\rfloor\), so \(h\in t^{-\lfloor c/m\rfloor}\mathcal O_{\Delta_p}\). This shows that the local contribution to the degree is \(\lfloor c/m\rfloor\), including the case \(c<0\). When the two multiple fibres lie over distinct points \(p_0,p_1\), the local degrees add:
\[
  \deg f_*(c_0B_0+c_1B_1)
  =\left\lfloor\frac{c_0}{m_0}\right\rfloor+
   \left\lfloor\frac{c_1}{m_1}\right\rfloor,
\]
which is the second assertion.
\end{proof}

\begin{lemma}[Kernel of pullback on multiple-fibre divisors]\label{lem:kernel}
Assume that the only multiple fibres of $f$ are $B_0$ over $p_0=0$ and $B_1$ over $p_1=1$, of multiplicities $m_0$ and $m_1$, with $B_0,B_1$ reduced and connected. Let $c_0,c_1\in\Z$. If
\[
  \mathcal O_X(c_0B_0+c_1B_1)\simeq f^*\mathcal M
\]
for some $\mathcal M\in\Pic(\Pj^1)$, then $m_0\mid c_0$ and $m_1\mid c_1$.
\end{lemma}

\begin{proof}
For $i=0,1$, the fibre $B_i$ maps to the single point $p_i\in\Pj^1$. Therefore the restriction of $f^*\mathcal M$ to $B_i$ is trivial: it is the fibre of $\mathcal M$ at $p_i$. Since $B_0\cap B_1=\varnothing$, restricting $\mathcal O_X(c_0B_0+c_1B_1)$ to $B_i$ gives
\[
  \mathcal O_X(c_iB_i)|_{B_i}
  \simeq N_{B_i/X}^{\otimes c_i},
\]
where $N_{B_i/X}=\mathcal O_X(B_i)|_{B_i}$ is the normal bundle. Thus $N_{B_i/X}^{\otimes c_i}\simeq\mathcal O_{B_i}$.

We now prove that the order of \(N_{B_i/X}\) in \(\Pic(B_i)\) is exactly \(m_i\). By the smoothness criterion \(\gcd(n_i,m_i)=1\) \cite[Proposition~2.3]{Via26log}, the cyclic generator acts freely on the total space near \(B_i\). In particular, its action on the central fibre is free, so the reduced fibre \(B_i\) is smooth and connected. After the full degree-\(m_i\) base change used in the twisted logarithmic transformation, the total space near \(B_i\) is the quotient of a smooth family by the free cyclic group \(\mu_{m_i}\), generated by \(\gamma_i\). Let
\[
  \pi_i\colon\widetilde B_i\longrightarrow B_i
\]
be the restriction to the central fibre. Then \(\widetilde B_i\) is a smooth connected abelian surface and \(\pi_i\) is a connected étale cyclic cover of degree \(m_i\).

Let \(\chi\colon\mu_{m_i}\to\C^\times\) be the character describing the action on the normal direction to \(\widetilde B_i\). Since the generator acts on the base-cover coordinate \(\sigma\) by \(\zeta_{m_i}\sigma\), one has \(\chi(\gamma_i)=\zeta_{m_i}\), so \(\chi\) is faithful. The normal bundle \(N_{B_i/X}\) is the line bundle associated with the principal \(\mu_{m_i}\)-bundle \(\widetilde B_i\to B_i\) and the character \(\chi\). Hence its \(m_i\)-th tensor power is trivial.

To see that no smaller positive power is trivial, suppose that \(N_{B_i/X}^{\otimes k}\simeq\mathcal O_{B_i}\) for some \(1\le k<m_i\). A trivialization of the associated line bundle for the character \(\chi^k\), with the usual inverse-character convention for descent through the principal \(\mu_{m_i}\)-bundle \(\widetilde B_i\to B_i\), corresponds to a nowhere-vanishing holomorphic function \(F\) on \(\widetilde B_i\) satisfying
\[
  F(\gamma_i x)=\chi(\gamma_i)^{-k}F(x)=\zeta_{m_i}^{-k}F(x).
\]
Because \(\widetilde B_i\) is compact and connected, \(F\) is constant, say \(F=c\neq0\); then \(c=\zeta_{m_i}^{-k}c\), a contradiction since \(1\le k<m_i\). Thus \(N_{B_i/X}\) has exact order \(m_i\) in \(\Pic(B_i)\). It follows that \(N_{B_i/X}^{\otimes c_i}\) can be trivial only if \(m_i\mid c_i\). Applying this for \(i=0,1\) proves the assertion.
\end{proof}

\begin{theorem}[Exact plurigenera]\label{thm:plurigenera}
Let $X=X_{3r,a_0,4s,a_1}(u)$ be a smooth member with $r,s\ge1$. For every integer $m\ge1$,
\begin{equation}\label{eq:plurigenera}
  P_m(X):=h^0(X,K_X^m)
  =
  \max\left\{
  -m+
  \left\lfloor\frac{m(r-1)}{3r}\right\rfloor+
  \left\lfloor\frac{m(3s-1)}{4s}\right\rfloor+1,\,
  0
  \right\}.
\end{equation}
Equivalently, if
\[
  \lambda_m:=
  -m+
  \left\lfloor\frac{m(r-1)}{3r}\right\rfloor+
  \left\lfloor\frac{m(3s-1)}{4s}\right\rfloor,
\]
then
\[
  P_m(X)=
  \begin{cases}
    \lambda_m+1,&\lambda_m\ge0,\\
    0,&\lambda_m<0.
  \end{cases}
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:characters},
\[
  K_X^m\simeq
  f^*\mathcal O_{\Pj^1}(-m)\otimes
  \mathcal O_X\bigl(m(r-1)B_0+m(3s-1)B_1\bigr).
\]
Taking pushforward and using Lemma~\ref{lem:pushforward} gives
\[
  f_*K_X^m\simeq
  \mathcal O_{\Pj^1}(\lambda_m).
\]
Since $f$ is proper and $H^0(X,K_X^m)=H^0(\Pj^1,f_*K_X^m)$, the formula follows from $h^0(\Pj^1,\mathcal O(d))=\max\{d+1,0\}$.
\end{proof}

\begin{corollary}[Kodaira dimension]\label{cor:kodaira}
Put
\[
  d:=rs-4s-3r.
\]
Then:
\begin{enumerate}[label=(\roman*)]
  \item If $d<0$, then $P_m(X)=0$ for all $m\ge1$ and $\kappa(X)=-\infty$.
  \item If $d=0$, then $K_X$ is torsion and $\kappa(X)=0$.
  \item If $d>0$, then $\kappa(X)=1$. Moreover, for every $j\ge1$,
        \[
          h^0\bigl(X,K_X^{12rsj}\bigr)=jd+1.
        \]
\end{enumerate}
\end{corollary}

\begin{proof}
For every $m\ge1$,
\[
  \lambda_m\le
  -m+\frac{m(r-1)}{3r}+\frac{m(3s-1)}{4s}
  =m\left(\frac1{12}-\frac1{3r}-\frac1{4s}\right)
  =\frac{md}{12rs}.
\]
Thus if $d<0$, then $\lambda_m\le-1$ and $P_m=0$. If $d=0$, then $\lambda_m\le0$, and the line bundle $K_X$ is torsion by \eqref{eq:KLMV}. If $d>0$, then $\lambda_m\to+\infty$, so $P_m=\lambda_m+1$ for large $m$ and grows linearly; hence $\kappa(X)=1$. For $m=12rsj$, the two floor terms are integers and
\[
  \lambda_{12rsj}=jd.
\]
\end{proof}

\begin{corollary}[All anti-plurigenera]\label{cor:antiplurigenera}
For every smooth member $X=X_{3r,a_0,4s,a_1}(u)$ with $r,s\ge1$ and every integer $m\ge1$,
\[
  P_{-m}(X):=h^0(X,-mK_X)
  =
  \max\left\{
  m-\left\lceil\frac{m(r-1)}{3r}\right\rceil
   -\left\lceil\frac{m(3s-1)}{4s}\right\rceil+1,\,
  0
  \right\}.
\]
In particular:
\begin{enumerate}[label=(\roman*)]
  \item for $m=1$,
        \[
          h^0(X,-K_X)=
          \begin{cases}
            1,&r=1,\\
            0,&r\ge2;
          \end{cases}
        \]
  \item if $d>0$, then $P_{-m}(X)=0$ for every $m\ge1$;
  \item if $d=0$, then $P_{-m}(X)=P_m(X)$ for every $m\ge1$;
  \item if $d<0$, then $\kappa(X,-K_X)=1$ and $P_{-m}(X)$ grows linearly in $m$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:characters},
\[
  -mK_X\simeq f^*\mathcal O_{\Pj^1}(m)\otimes
  \mathcal O_X\bigl(-m(r-1)B_0-m(3s-1)B_1\bigr).
\]
Lemma~\ref{lem:pushforward} yields
\[
  f_*(-mK_X)\simeq
  \mathcal O_{\Pj^1}(\mu_m),
\]
where
\[
  \mu_m=m-
  \left\lceil\frac{m(r-1)}{3r}\right\rceil-
  \left\lceil\frac{m(3s-1)}{4s}\right\rceil .
\]
Hence $P_{-m}(X)=\max\{\mu_m+1,0\}$, giving the displayed formula. For $m=1$, the second fraction is positive and hence has ceiling $1$, while the first fraction is positive with ceiling $1$ when \(r\ge2\) and vanishes when \(r=1\); this gives (i).

Now let
\[
  \alpha:=\frac{r-1}{3r}+\frac{3s-1}{4s}=1+\frac{d}{12rs}.
\]
Then
\[
  m-\frac{m(r-1)}{3r}-\frac{m(3s-1)}{4s}=-\frac{md}{12rs}.
\]
If $d>0$, then $\mu_m\le -md/(12rs)<0$, so $\mu_m\le-1$ and $P_{-m}=0$ for all $m$. If $d=0$, then $K_X$ is torsion. For any torsion line bundle $L$ on a compact connected manifold, a nonzero section of $L$ has an effective divisor $D$ with $L\simeq\mathcal O_X(D)$; for a multiple $N$ with $L^{\otimes N}\simeq\mathcal O_X$, the section $s^N$ is a global holomorphic function vanishing along $ND$. Such a function must be constant, so $D=0$ and $L\simeq\mathcal O_X$. Applying this to $L=K_X^{\otimes m}$ and to $L=K_X^{\otimes(-m)}$ shows that both plurigenera are $1$ when $K_X^{\otimes m}\simeq\mathcal O_X$ and $0$ otherwise; hence $P_{-m}=P_m$. Finally, if $d<0$, then
\[
  \mu_m>-\frac{md}{12rs}-2,
\]
so $P_{-m}$ grows linearly and in particular $\kappa(X,-K_X)\ge1$. To see that the Kodaira dimension is at most $1$, let $T=f^{-1}(t)$ be a smooth fibre, an abelian surface, for a general $t$. Adjunction together with triviality of the normal bundle $N_{T/X}$ gives
\[
  K_X|_T\simeq K_T\simeq\mathcal O_T,
\]
and hence $(-mK_X)|_T\simeq\mathcal O_T$ for every $m\ge1$. Every section in $H^0(X,-mK_X)$ therefore restricts to a holomorphic function on the compact connected torus $T$, and is consequently constant. Thus, on a dense open set of smooth fibres, the rational map defined by $|-mK_X|$ is constant along the fibres of $f$ and factors rationally through $f$; in particular its image has dimension at most $1$. Hence $\kappa(X,-K_X)\le1$, and together with the linear growth we obtain $\kappa(X,-K_X)=1$.
\end{proof}

\begin{example}[Nonzero anti-plurigenera in negative Kodaira dimension]\label{ex:antipluri}
Take $(r,s)=(2,1)$. Then $m_0=6$, $m_1=4$, and
\[
  d=rs-4s-3r=2-4-6=-8<0.
\]
By Lemma~\ref{lem:characters},
\[
  K_X\simeq f^*\mathcal O_{\mathbb P^1}(-1)\otimes
  \mathcal O_X(B_0+2B_1).
\]
Theorem~\ref{thm:plurigenera} gives $P_m(X)=0$ for all $m\ge1$, so $\kappa(X)=-\infty$. On the other hand,
\[
  P_{-m}(X)
  =\max\left\{m-\left\lceil\frac m6\right\rceil-\left\lceil\frac m2\right\rceil+1,\,0\right\}.
\]
In particular,
\[
  P_{-1}=0,\qquad P_{-2}=1,\qquad P_{-3}=1,\qquad P_{-4}=2,\qquad P_{-6}=3,
\]
and $P_{-m}(X)=\frac m3+O(1)$ as $m\to\infty$, in agreement with Corollary~\ref{cor:antiplurigenera}. The minimal descent index is
\[
  q_0=\frac6{\gcd(1,3)}=6,\qquad
  q_1=\frac4{\gcd(2,4)}=2,\qquad
  q=\operatorname{lcm}(6,2)=6,
\]
and indeed $K_X^6\simeq f^*\mathcal O_{\mathbb P^1}(-2)$ while $q$ is minimal.
\end{example}

\subsection{Torsion order in the Kodaira-dimension-zero case}\label{subsec:torsionorder}

In this subsection we use the exact canonical formula to compute the torsion order of \(K_X\) when \(\kappa(X)=0\), obtaining a refinement not visible from the power formula alone. When $d=0$, the equation
\[
  rs-4s-3r=0
\]
is equivalent to
\[
  (r-4)(s-3)=12.
\]
With $r,s\ge1$, the negative factors that can occur are
$r-4\in\{-3,-2,-1\}$ and $s-3\in\{-2,-1\}$, whose products never equal $12$; hence only the positive factor pairs contribute, and the only solutions are
\[
  (r,s)\in
  \{(5,15),(6,9),(7,7),(8,6),(10,5),(16,4)\}.
\]
In these cases $K_X$ is torsion, and by Theorem~\ref{thm:plurigenera} the plurigenus $P_m(X)$ takes only the values $0$ and $1$. Moreover, $P_m(X)=1$ if and only if $K_X^m$ is trivial: a nonzero section of a torsion line bundle gives an effective divisor whose suitable positive multiple is principal with no poles, and hence must vanish. Thus the order of $K_X$ is the least positive integer $m$ such that $\lambda_m=0$, equivalently such that $P_m(X)=1$.

Using formula \eqref{eq:plurigenera} gives:

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
$(r,s)$ & $(m_0,m_1)$ & $\operatorname{ord}(K_X)$ & $P_m(X)=1$ ($m\ge1$) iff \\
\midrule
$(5,15)$ & $(15,60)$ & $15$ & $15\mid m$\\
$(6,9)$  & $(18,36)$ & $18$ & $18\mid m$\\
$(7,7)$  & $(21,28)$ & $7$  & $7\mid m$\\
$(8,6)$  & $(24,24)$ & $24$ & $24\mid m$\\
$(10,5)$ & $(30,20)$ & $10$ & $10\mid m$\\
$(16,4)$ & $(48,16)$ & $16$ & $16\mid m$\\
\bottomrule
\end{tabular}
\caption{Torsion order of $K_X$ in the case $d=0$; here $P_m(X)=1$ if and only if $\operatorname{ord}(K_X)\mid m$.}
\end{table}

In particular, in none of the Kodaira-dimension-zero cases is $K_X$ trivial, and all these members have nontrivial canonical torsion. In the Kodaira-dimension-zero cases $d=0$, we also recover the previously known formula on the subsequence of multiples of $12rs$:
\[
  h^0\bigl(X,K_X^{12rsj}\bigr)=1=jd+1
\]
for all $j\ge1$, while \eqref{eq:plurigenera} gives the exact value for every $m$.

\begin{example}[Nontrivial canonical torsion in Kodaira dimension zero]\label{ex:kappa0}
Take $(r,s)=(7,7)$. Then $m_0=21$, $m_1=28$, $d=0$, and Lemma~\ref{lem:characters} gives
\[
  K_X\simeq f^*\mathcal O_{\mathbb P^1}(-1)\otimes
  \mathcal O_X(6B_0+20B_1).
\]
Here
\[
  q_0=\frac{21}{\gcd(6,3)}=7,\qquad
  q_1=\frac{28}{\gcd(20,4)}=7,\qquad
  q=\operatorname{lcm}(7,7)=7.
\]
Hence $K_X^7\simeq\mathcal O_X$, while $K_X^k\not\simeq\mathcal O_X$ for $1\le k\le6$. Equivalently, by Theorem~\ref{thm:plurigenera},
\[
  P_m(X)=
  \begin{cases}
    1,&7\mid m,\\
    0,&7\nmid m,
  \end{cases}
  \qquad
  P_{-m}(X)=P_m(X)\quad\text{for all }m\ge1.
\]
In particular $K_X$ is nontrivial torsion of exact order $7$, and since $r=7\ge2$ one has $h^0(X,-K_X)=0$.
\end{example}

\begin{corollary}[The simply connected locus avoids Kodaira dimension zero]\label{cor:s6kappa}
Assume in addition that $\gcd(m_0,m_1)=\gcd(3r,4s)=1$, which is Viaclovsky's admissibility condition for the simply connected six-sphere members. Then $d\neq0$. Consequently such a member has
\[
  \kappa(X)=
  \begin{cases}
    -\infty,&d<0,\\
    1,&d>0,
  \end{cases}
\]
and both values occur: $(r,s)=(1,1)$ gives $d=-6$, while $(r,s)=(7,8)$ gives $d=3$ and satisfies $\gcd(21,32)=1$.
\end{corollary}

\begin{proof}
For each of the six pairs in the table, the gcd of $3r$ and $4s$ is strictly larger than $1$:
\[
\begin{array}{c|cccccc}
(r,s)&(5,15)&(6,9)&(7,7)&(8,6)&(10,5)&(16,4)\\ \hline
\gcd(3r,4s)&15&18&7&24&10&16.
\end{array}
\]
Thus $d\neq0$ under the coprimality hypothesis. The sign alternatives are then those of Corollary~\ref{cor:kodaira}, and the two displayed examples are immediate substitutions.
\end{proof}

\subsection{Minimal exponent descending to the base}\label{subsec:minimaldescent}

In this subsection we determine the minimal exponent for which a power of \(K_X\) descends to the base and identify the Iitaka fibrations in all three signs of \(d\). The exact canonical formula also determines when a positive power of \(K_X\) is pulled back from \(\Pj^1\). Define
\[
  q_0:=\frac{3r}{\gcd(r-1,3)},\qquad
  q_1:=\frac{4s}{\gcd(3s-1,4)},\qquad
  q:=\operatorname{lcm}(q_0,q_1).
\]
Note that \(\gcd(r-1,3r)=\gcd(r-1,3)\) and \(\gcd(3s-1,4s)=\gcd(3s-1,4)\).

\begin{corollary}[Canonical descent and torsion]\label{cor:descent}
Let \(q\) be as above. Then:
\begin{enumerate}[label=(\roman*)]
  \item \(q\) is the least positive integer such that there exists a line bundle
        \(\mathcal L\) on \(\Pj^1\) with
        \[
          K_X^q\simeq f^*\mathcal L.
        \]
  \item More precisely,
        \[
          K_X^q\simeq f^*\mathcal O_{\Pj^1}\left(\frac{qd}{12rs}\right),
          \qquad
          \frac{qd}{12rs}\in\Z .
        \]
  \item If \(d=0\), then \(q=\operatorname{ord}(K_X)\); thus the table above is a special case of the descent index.
  \item In general, for any \(m\ge1\),
        \[
          K_X^m\simeq f^*\mathcal L_m
          \quad\text{for some }\mathcal L_m\in\Pic(\Pj^1)
          \quad\Longleftrightarrow\quad
          q\mid m.
        \]
\end{enumerate}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:characters},
\[
  K_X^m\simeq f^*\mathcal O_{\Pj^1}(-m)\otimes
  \mathcal O_X\bigl(m(r-1)B_0+m(3s-1)B_1\bigr),
  \qquad r-1=\kappa_0,\quad 3s-1=\kappa_1.
\]
This is a pullback from $\Pj^1$ if and only if
\[
  \mathcal O_X(m\kappa_0B_0+m\kappa_1B_1)
  \simeq f^*\mathcal M
\]
for some $\mathcal M\in\Pic(\Pj^1)$. By Lemma~\ref{lem:kernel}, this forces
\[
  m_0\mid m\kappa_0,\qquad m_1\mid m\kappa_1,
\]
that is,
\[
  \frac{m(r-1)}{3r}\in\Z
  \quad\text{and}\quad
  \frac{m(3s-1)}{4s}\in\Z.
\]
Conversely, if these two divisibilities hold, the relations \(m_0B_0=f^*(0)\) and \(m_1B_1=f^*(1)\) exhibit the required pullback explicitly. The least positive solutions of the two divisibility conditions are \(q_0\) and \(q_1\), respectively, so the least common solution is \(q=\operatorname{lcm}(q_0,q_1)\). For \(m=q\), set
\[
  \alpha_0:=\frac{q(r-1)}{3r},\qquad
  \alpha_1:=\frac{q(3s-1)}{4s};
\]
both are integers, and
\[
  -q+\alpha_0+\alpha_1
  =-q+q\left(\frac{r-1}{3r}+\frac{3s-1}{4s}\right)
  =\frac{qd}{12rs}\in\Z.
\]
This proves (i), (ii) and (iv). If \(d=0\), the twist above has degree $qd/(12rs)=0$, so $K_X^q\simeq\mathcal O_X$; by minimality of $q$, this is the exact torsion order.
\end{proof}

\begin{example}[Minimal canonical descent with nontrivial indices]\label{ex:descent}
Take $(r,s)=(7,8)$. Then $m_0=21$, $m_1=32$, $\gcd(m_0,m_1)=1$, and
\[
  d=rs-4s-3r=56-32-21=3>0.
\]
Here
\[
  q_0=\frac{21}{\gcd(6,3)}=7,\qquad
  q_1=\frac{32}{\gcd(23,4)}=32,\qquad
  q=\operatorname{lcm}(7,32)=224.
\]
Consequently $K_X^7$ and $K_X^{32}$ do not descend to $\Pj^1$, while
\[
  K_X^{224}\simeq
  f^*\mathcal O_{\Pj^1}\!\left(\frac{224\cdot3}{12\cdot7\cdot8}\right)
  =f^*\mathcal O_{\Pj^1}(1).
\]
For instance, \eqref{eq:plurigenera} gives $P_1(X)=\cdots=P_6(X)=0$ and $P_7(X)=1$, while $P_{224}(X)=2$. Thus the minimal descent exponent can be much larger than the multiplicity factors \(m_0,m_1\), while the first nonvanishing plurigenus occurs at the smaller index \(7\).
\end{example}

\begin{corollary}[Complete canonical growth and Iitaka fibrations]\label{cor:canonicalgrowth}
The following assertions hold for every $r,s\ge1$.
\begin{enumerate}[label=(\roman*)]
  \item One has $q\ge2$; in particular $K_X$ itself is never a pullback of a line bundle on $\Pj^1$.
  \item If $d>0$, then for all sufficiently large $m$,
        \[
          P_m(X)-\frac{md}{12rs}
          =
          1-\left\{\frac{m(r-1)}{3r}\right\}
          -\left\{\frac{m(3s-1)}{4s}\right\},
        \]
        and in particular $-1<P_m(X)-\dfrac{md}{12rs}\le1$, hence
        $P_m(X)=\dfrac{d}{12rs}m+O(1)$. Moreover, whenever \(H^0(X,K_X^m)\ne0\), every \(m\)-canonical rational map is constant on the smooth fibres of \(f\) and hence factors rationally through \(f\); for every sufficiently large multiple of \(q\), the Iitaka fibration for \(K_X\) is birational to the morphism \(f\) (in particular, it has the same generic fibre).
  \item If $d<0$, then
        \[
          P_{-m}(X)=\frac{-d}{12rs}m+O(1)
          \qquad(m\to\infty),
        \]
        and for every sufficiently large $m$, the Iitaka fibration for $-K_X$ is birational to the morphism $f$.
\end{enumerate}
\end{corollary}

\begin{proof}
For (i), note that
\[
  q_1=\frac{4s}{\gcd(3s-1,4s)}
\]
cannot equal $1$, since $4s>3s-1>0$ and hence $4s\nmid(3s-1)$. Thus $q_1\ge2$, and consequently $q\ge2$. By Corollary~\ref{cor:descent}, $K_X$ descends to the base only when \(q\mid 1\), which is impossible since \(q\ge2\).

For (ii), write
\[
  \lambda_m=-m+\left\lfloor\frac{m(r-1)}{3r}\right\rfloor
  +\left\lfloor\frac{m(3s-1)}{4s}\right\rfloor.
\]
Using $\lfloor x\rfloor=x-\{x\}$ gives
\[
  \lambda_m=\frac{md}{12rs}
  -\left\{\frac{m(r-1)}{3r}\right\}
  -\left\{\frac{m(3s-1)}{4s}\right\}.
\]
For $m\gg0$ one has $\lambda_m\ge0$, so $P_m=\lambda_m+1$; the displayed estimate follows because each fractional part lies in $[0,1)$. This also proves the asserted $O(1)$-asymptotic.

Now let $T=f^{-1}(t)$ be a smooth fibre of $f$, an abelian surface. Adjunction together with triviality of the normal bundle $N_{T/X}$ gives \(K_X|_T\simeq K_T\simeq\mathcal O_T\), and hence \(K_X^m|_T\simeq\mathcal O_T\) for every \(m\). Thus every section in $H^0(X,K_X^m)$ restricts to a holomorphic function on $T$, hence to a constant. Equivalently, the pushforward calculation of Theorem~\ref{thm:plurigenera} identifies the complete system $|mK_X|$ with the pullback of $|\mathcal O_{\Pj^1}(\lambda_m)|$ after removing its fixed multiple-fibre part.

If $d>0$, then for all sufficiently large $m$ one has $\lambda_m\ge1$; the complete linear system $\mathcal O_{\Pj^1}(\lambda_m)$ then gives the rational normal curve embedding, so the induced rational map is birational to $f$. This identifies the Iitaka fibration of $K_X$ up to birational equivalence with $f$.

For (iii), the pushforward formula in the proof of Corollary~\ref{cor:antiplurigenera} gives
\[
  \mu_m=m-\left\lceil\frac{m(r-1)}{3r}\right\rceil
  -\left\lceil\frac{m(3s-1)}{4s}\right\rceil
  =-\frac{md}{12rs}+O(1).
\]
Since $d<0$, one has $\mu_m\to+\infty$, so $P_{-m}=\mu_m+1=\frac{-d}{12rs}m+O(1)$. Moreover, $f_*(-mK_X)\simeq\mathcal O_{\Pj^1}(\mu_m)$ by the proof of Corollary~\ref{cor:antiplurigenera}; hence for sufficiently large $m$ the complete anticanonical system is obtained from $|\mathcal O_{\Pj^1}(\mu_m)|$ and defines the same birational fibration as $f$. Thus the Iitaka fibration for $-K_X$ is birational to $f$.
\end{proof}

\section{Local Tate degeneration of the reduced bielliptic fibres}\label{sec:tate}

Throughout this section Inputs~\ref{inp:monodromy}--\ref{inp:goodred} recalled in Section~\ref{sec:prelim} are in force. We use without further repetition the three objects (A)--(C) of Subsection~\ref{subsec:threeobjects}, the notation of Subsection~\ref{subsec:notation}, and the Albanese identification and monodromy computation of Subsection~\ref{subsec:torsiontranslation}.

The goal of this section is to describe the degeneration, as the Engel parameter \(u\to0\), of the Albanese elliptic curves of the reduced bielliptic fibres \(B_i(u)\) over the two logarithmic-transformation points \(p_i\in\{0,1\}\) of \(f\). The reference period is carried by the quotient-generator cycle \(u_i\), while the invariant circle class \(\delta\) has constant period; this is the essential point of the period computation of Proposition~\ref{prop:prelog} and Lemma~\ref{lem:monodromyW}. With \(l_0=3\), \(l_1=2\) and \(N_i=m_i/l_i\), the reference curve has Tate parameter of vanishing order \(l_i\). The torsion translation \(a_i\) then acts by an isogeny of degree \(m_i\) which changes the Tate parameter to a root-of-unity multiple of its \(m_i\)-th root, with exponent \(l_i/m_i=1/N_i\) in \(u\). It becomes single-valued on the minimal cyclic cover \(u=v^{N_i}\), where the framed parameter has vanishing order one.

The results below determine the intrinsic data \(N_i,e_i=1/N_i,h_i=N_i,\xi_i\), the minimal cyclic cover \(u=v^{N_i}\), and the precise sense in which the resulting fixed-data model does or does not descend. To keep the statements unambiguous we first distinguish the ambient presentation, the constant-coordinate model, and the reference curve.

\subsection{The framed period lattice and its Tate parameter}

In this subsection we construct the framed period lattice and compute its Tate parameter on a chosen branch. This computation is the point of departure for the descent analysis of Subsection~\ref{subsec:descent} and the arithmetic exhaustion of Subsection~\ref{subsec:arithmetic}. The presentation \eqref{eq:Alb} is obtained after choosing a branch of \(\log u\) and a marked period basis and, as explained in Lemma~\ref{lem:monodromyW}, is only a local presentation on a simply connected branch. To keep track of this branch-dependent presentation, we introduce on the logarithmic universal cover \(\widetilde\Delta_u^*\) the \emph{framed elliptic curve}
\begin{equation}\label{eq:framed}
  \mathcal E_i^{\mathrm{fr}}(u)
  :=\mathbb C/\Lambda_i^{\mathrm{fr}}(u),
  \qquad
  \Lambda_i^{\mathrm{fr}}(u)
  :=\mathbb Z+\mathbb Z\tau_i(u)
  +\mathbb Z\,\frac{R_i+n_i\tau_i(u)}{m_i},
  \qquad R_i:=l_i\rho_i.
\end{equation}
For the chosen branch and marking, the fibre of \(\mathcal E_i^{\mathrm{fr}}(u)\) agrees with the Albanese fibre of \(B_i(u)\) by the period-lattice calculation above. Under analytic continuation around \(u=0\) one has \(\tau_i\mapsto\tau_i+l_i\), so the translation vector is replaced by
\[
  \frac{R_i+n_i(\tau_i+l_i)}{m_i}
  =\frac{R_i+n_i\tau_i}{m_i}+\frac{n_i}{N_i}.
\]
The precise descent criterion, minimal cover, and deck action are given in Proposition~\ref{prop:descentframed}. The reference curve remains the single-valued \(E_i^{(0)}(u)\), while \(\mathcal E_i^{\mathrm{fr}}\) is the framed model of the fixed-data construction; see Remark~\ref{rem:descentmodel}.

We now compute the resulting Tate parameter. In the notation of \eqref{eq:prelog}, on the logarithmic cover where the branch of \(\tau_i\) is fixed, put
\[
  \Lambda_i(u):=\Z+\Z\tau_i(u),
  \qquad
  q_i^{(0)}(u)=e^{2\pi\sqrt{-1}\,\tau_i(u)}
  =\bigl(\widehat q_i(u)\bigr)^{l_i},
\]
where \(\widehat q_i(u)=e^{2\pi\sqrt{-1}\widehat\tau_i(u)}=u\,e^{2\pi\sqrt{-1}\psi_i(u)}\). Thus \(\widehat q_i\) has a simple zero and \(q_i^{(0)}\) has a zero of order \(l_i\). Write
\[
  \widehat q_i(u)=d_i u+O(u^2),
  \qquad
  d_i:=e^{2\pi\sqrt{-1}\psi_i(0)}\in\C^\times,
  \qquad
  c_i:=d_i^{l_i}, \qquad
  \widetilde c_i(u):=\frac{q_i^{(0)}(u)}{u^{l_i}}=c_i+O(u).
\]
The torsion vector is
\[
  a_i=\frac{\rho_i\delta+n_i u_i}{m_i}
  =\frac{l_i\rho_i\,\varepsilon_i+n_i u_i}{m_i}
  =\frac{R_i\,\varepsilon_i+n_i u_i}{m_i}.
\]
Under the normalized reference identification \(\alpha(\varepsilon_i)=1/l_i\), \(\alpha(u_i)=\widehat\tau_i\), and the homothety by \(l_i\) that sends \(\varepsilon_i\) to \(1\) and \(u_i\) to \(\tau_i\), the class of \(a_i\) has coordinates \((R_i+n_i\tau_i)/m_i\). We introduce the following marked data associated to \(i\).

\begin{definition}\label{def:tatedata}
Set
\[
  N_i:=\frac{m_i}{l_i}
  \qquad\text{so that}\qquad
  N_0=r,\quad N_1=2s,
\]
and
\[
  D_i:=\gcd(\rho_i,N_i)
  \quad(\text{with }\gcd(0,N_i):=N_i).
\]
Choose an integer \(\nu_i\) satisfying
\[
  \nu_i\,n_i\equiv 1\pmod{m_i}
  \qquad(0\le \nu_i<m_i),
\]
and define
\[
  \xi_i:=\exp\left(\frac{2\pi\sqrt{-1}\,\nu_i R_i}{m_i}\right)
       =\exp\left(\frac{2\pi\sqrt{-1}\,\nu_i\rho_i}{N_i}\right)\in\mu_{N_i}.
\]
Finally put
\[
  e_i:=\frac{l_i}{m_i}=\frac1{N_i},
  \qquad
  h_i:=N_i.
\]
The integer \(N_i=h_i\) is the reduced denominator of \(e_i\), and \(h_ie_i=1\). Changing \(\nu_i\) by a multiple of \(m_i\) multiplies the exponent in \(\xi_i\) by an integer, since \(R_i\in\Z\), and hence does not change \(\xi_i\); thus \(\xi_i\) depends only on the data \((\rho_i,n_i)\), the integer \(l_i\), and the fixed marked period basis. The exact order of \(\xi_i\) is \(N_i/D_i\).
\end{definition}

We record the lattice calculation behind the framed Tate parameter. The coefficients of \(\tau_i\) in \(\Lambda_i^{\mathrm{fr}}(u)\) form
\[
  \Z+\frac{n_i}{m_i}\Z=\frac1{m_i}\Z,
\]
because \(\gcd(n_i,m_i)=1\). Thus a period with smallest positive \(\tau_i\)-coefficient has coefficient \(1/m_i\). Since \(\nu_in_i=1+s\,m_i\) for some \(s\in\Z\),
\[
  \nu_i\,\frac{R_i+n_i\tau_i}{m_i}
  =\frac{\nu_iR_i}{m_i}+\frac{\tau_i}{m_i}+s\tau_i.
\]
Subtracting \(s\tau_i\in\Lambda_i^{\mathrm{fr}}\), we obtain the vector
\[
  w_i:=\frac{\tau_i}{m_i}+\frac{\nu_iR_i}{m_i}
  =\frac{\tau_i+\nu_iR_i}{m_i}\in\Lambda_i^{\mathrm{fr}}(u).
\]
Since \(\tau_i\) is already in the lattice and \(m_iw_i=\tau_i+\nu_iR_i\) with \(\nu_iR_i\in\Z\), the pair \(\{1,w_i\}\) is a \(\Z\)-basis of \(\Lambda_i^{\mathrm{fr}}(u)\): the real subgroup of \(\Lambda_i^{\mathrm{fr}}(u)\) is \(\Z\), and the \(\tau_i\)-coefficient subgroup is \((1/m_i)\Z\). Therefore, on a branch of \(\tau_i\) and after fixing a local branch of the \(N_i\)-th root of the holomorphic unit \(\widehat q_i(u)/u\) in \eqref{eq:prelog},
\begin{equation}\label{eq:Tateactual}
  \mathcal E_i^{\mathrm{fr}}(u)\cong
  \C^\times/\left\langle
  \xi_i\,\bigl(\widehat q_i(u)\bigr)^{1/N_i}
  \right\rangle
  =
  \C^\times/\left\langle
  \xi_i\,\bigl(q_i^{(0)}(u)\bigr)^{1/m_i}
  \right\rangle .
\end{equation}
Changing the branch of the \(N_i\)-th root multiplies the Tate parameter by an \(N_i\)-th root of unity, and \(\xi_i\) itself is unchanged. The monodromy, minimal cyclic cover and deck action are established in Proposition~\ref{prop:descentframed}; on that cover we denote the single-valued Tate parameter by \(Q_i(v)\).

\subsection{Descent on cyclic covers and the Tate model}\label{subsec:descent}

In this subsection we formalize marked and unmarked descent, determine the minimal cyclic cover of the framed model, and compare the constant-coordinate model with arbitrary global presentations. These results are used in Subsection~\ref{subsec:arithmetic} to obtain the globalization criterion for the torsion kernel. The Tate parameter computed above is naturally defined on a branch. We now determine the minimal cyclic cover on which the fixed-data model becomes single-valued, decide which marked and unmarked data descend, and isolate the statements that depend on the constant-coordinate presentation.

We first fix the meaning of descent used below. Let \(k\ge1\) and let
\[
  \pi_k\colon\Delta_v^*\longrightarrow\Delta_u^*,\qquad u=v^k,
\]
be the cyclic cover, with deck generator \(v\mapsto\zeta_kv\). A branch of the fixed-data model determines for \(v\in\Delta_v^*\) the lattice \(\Lambda_i^{\mathrm{fr}}(\tau_i(v^k))\).

\begin{definition}[Marked and unmarked descent]\label{def:descent}
Let \(i\in\{0,1\}\) and \(k\ge1\). The marked data of the fixed-data model at a branch of the period are the lattice \(\Lambda_i^{\mathrm{fr}}(\tau_i)\) together with the class
\[
  \bigl[v_i^{\mathrm{fr}}(\tau_i)\bigr]\in
  \C/\Lambda_i^{\mathrm{fr}}(\tau_i),
  \qquad
  v_i^{\mathrm{fr}}(\tau_i):=\frac{R_i+n_i\tau_i}{m_i}
  =\frac{l_i\rho_i+n_i\tau_i}{m_i},
\]
of the distinguished torsion generator. An isomorphism of marked data is required to preserve both the lattice and this torsion class.
\begin{enumerate}[label=(\roman*)]
  \item The \emph{marked fixed-data model descends to \(\Delta_v^*\) over \(u=v^k\)} if the period ratio \(\tau_i\) may be replaced by a single-valued holomorphic function on \(\Delta_v^*\) in such a way that the marked data are preserved after \(k\) loops around \(u=0\), i.e.
  \[
    \Lambda_i^{\mathrm{fr}}(\tau_i+kl_i)=\Lambda_i^{\mathrm{fr}}(\tau_i),
    \qquad
    \bigl[v_i^{\mathrm{fr}}(\tau_i+kl_i)\bigr]
    =
    \bigl[v_i^{\mathrm{fr}}(\tau_i)\bigr]
    \quad\text{in }\C/\Lambda_i^{\mathrm{fr}}(\tau_i).
  \]
  \item The \emph{underlying unmarked elliptic curve of the fixed-data model descends to \(\Delta_v^*\) over \(u=v^k\)} if there exists a holomorphic family of elliptic curves \(\mathcal E\to\Delta_v^*\) whose fibre over \(v\in\Delta_v^*\) is isomorphic to the fixed-data fibre
  \[
    \C/\Lambda_i^{\mathrm{fr}}(\tau_i(v^k))
  \]
  on the chosen branch, without requiring the isomorphism to preserve the inclusion in \(\C\) or the period marking.
  \item Descent to the punctured \(u\)-disc itself is the case \(k=1\). The family is \emph{minimal} among cyclic covers if \(k\) is the least positive integer with the stated property.
\end{enumerate}
\end{definition}

\begin{proposition}[Descent of the marked framed model]\label{prop:descentframed}
Let \(N_i,D_i,e_i,h_i,\xi_i\) be as in Definition~\ref{def:tatedata}, so \(h_i=N_i\), and let \(\pi_h:\Delta_v^*\to\Delta_u^*\), \(u=v^{h_i}=v^{N_i}\), be the cyclic cover of order \(N_i\).
\begin{enumerate}[label=(\roman*)]
  \item After \(k\) analytic continuations around \(u=0\), the relation \(\tau_i\mapsto\tau_i+kl_i\) yields
  \[
    \Lambda_i^{\mathrm{fr}}(\tau_i+kl_i)
    =
    \mathbb Z+\mathbb Z\tau_i
    +\mathbb Z\left(
    \frac{R_i+n_i\tau_i}{m_i}
    +k\frac{n_i}{N_i}
    \right).
    \qquad (N_i=m_i/l_i)
  \]
  The subgroup of \(\Lambda_i^{\mathrm{fr}}(\tau_i)\) consisting of real numbers is \(\mathbb Z\). Hence
  \(\Lambda_i^{\mathrm{fr}}(\tau_i+kl_i)=\Lambda_i^{\mathrm{fr}}(\tau_i)\)
  if and only if \(kn_i/N_i\in\mathbb Z\), equivalently \(N_i\mid k\) (because \(\gcd(n_i,m_i)=1\) implies \(\gcd(n_i,N_i)=1\)). Under the same condition,
  \[
    v_i^{\mathrm{fr}}(\tau_i+kl_i)-v_i^{\mathrm{fr}}(\tau_i)=\frac{kn_i}{N_i}\in\Lambda_i^{\mathrm{fr}}(\tau_i),
  \]
  so the distinguished torsion class is also preserved. In particular, the least positive integer \(k\) with this property is \(h_i=N_i\), and the marked fixed-data model of Definition~\ref{def:descent}(i) descends to \(\Delta_v^*\) over \(u=v^k\) if and only if \(N_i\mid k\).
  \item For every \(k\ge1\), after fixing a branch of the \(1/N_i\)-th power (equivalently, of the \(1/m_i\)-th power of \(q_i^{(0)}(v^k)/v^{kl_i}\)) of the holomorphic unit \(\widehat q_i(v^k)/v^k\) near \(v=0\), the pulled-back expression
  \(\xi_i(\widehat q_i(v^k))^{1/N_i}\) admits a single-valued holomorphic branch in an open neighbourhood of \(v=0\) if and only if \(k/N_i\in\Z\), equivalently \(h_i=N_i\mid k\). Hence \(N_i\) is the minimal order among cyclic covers \(u=v^k\) of the punctured \(u\)-disc on which the marked Tate parameter is single-valued.
  \item On the cover \(u=v^{N_i}\), the deck transformation \(v\mapsto\zeta_{N_i}v\) acts by
  \[
    Q_i(\zeta_{N_i}v)=\exp(2\pi\sqrt{-1}/N_i)\,Q_i(v)
    =\exp(2\pi\sqrt{-1}\,e_i)\,Q_i(v),
  \]
  and
  \[
    j\bigl(Q_i(\zeta_{N_i}v)\bigr)
    =\exp(-2\pi\sqrt{-1}/N_i)\,Q_i(v)^{-1}+744+O\bigl(Q_i(v)\bigr).
  \]
  If \(N_i>1\), then neither \(Q_i(v)\) nor \(j(Q_i(v))\) is invariant under the deck group, so neither descends to a function of \(u\).
\end{enumerate}
\end{proposition}

\begin{proof}
Part (i) follows from the lattice computation: after \(k\) loops the generator \((R_i+n_i\tau_i)/m_i\) is replaced by
\[
  \frac{R_i+n_i(\tau_i+kl_i)}{m_i}
  =\frac{R_i+n_i\tau_i}{m_i}+k\frac{n_i}{N_i}.
\]
The shift is real, and the real elements of \(\Z+\Z\tau_i+\Z(R_i+n_i\tau_i)/m_i\) are integers: writing an element as \(a+b\tau_i+c(R_i+n_i\tau_i)/m_i\) with \(a,b,c\in\Z\), the vanishing of its \(\tau_i\)-coefficient forces \(c=m_i h\) and \(b=-hn_i\) for some \(h\in\Z\), so the real part is \(a+hR_i\in\Z\). Thus the lattice is preserved exactly when \(kn_i/N_i\in\Z\); since \(\gcd(n_i,N_i)=1\), this is equivalent to \(N_i\mid k\). The same congruence shows that the torsion class is preserved.

For (ii), by \eqref{eq:prelog} one has \(\widehat q_i(v^k)=d_iv^k(1+O(v^k))\), so
\[
  \xi_i\bigl(\widehat q_i(v^k)\bigr)^{1/N_i}
  =\xi_i d_i^{1/N_i}v^{k/N_i}\bigl(1+O(v^k)\bigr)^{1/N_i}.
\]
After fixing a branch of \(d_i^{1/N_i}\) and of the holomorphic unit, this admits a single-valued holomorphic branch near \(v=0\) precisely when \(k/N_i\in\Z\), equivalently \(N_i\mid k\).

For (iii), since \(N_ie_i=1\), the expression
\[
  Q_i(v)=\xi_i d_i^{1/N_i}v\bigl(1+O(v^{N_i})\bigr)^{1/N_i}
\]
satisfies
\[
  Q_i(\zeta_{N_i}v)
  =\xi_i d_i^{1/N_i}\zeta_{N_i}v\bigl(1+O(v^{N_i})\bigr)^{1/N_i}
  =\exp(2\pi\sqrt{-1}/N_i)\,Q_i(v).
\]
Substituting into the Tate expansion \(j(Q)=Q^{-1}+744+O(Q)\) gives the second displayed identity. If \(N_i>1\), the leading terms of \(Q_i\) and \(j(Q_i)\) change by a nontrivial root of unity under the deck transformation, so neither descends to the \(u\)-disc.
\end{proof}

\begin{proposition}[Descent of the unmarked framed curve]\label{prop:descentunmarked}
With the notation of Proposition~\ref{prop:descentframed}, the \(j\)-invariant of the fixed-data framed curve on the cover \(u=v^{h_i}=v^{N_i}\) has Laurent expansion
\[
  F(v):=j(Q_i(v))
  =\xi_i^{-1}d_i^{-1/N_i}v^{-1}\bigl(1+O(v^{N_i})\bigr)+744+O(v).
\]
It is the pullback of a meromorphic function under \(u=v^{N_i}\) near \(v=0\) if and only if \(N_i=1\). More generally, the underlying unmarked elliptic curve of the fixed-data model descends as a holomorphic family over \(\Delta_v^*\) under \(u=v^k\) if and only if \(N_i\mid k\). This is a statement about the constant-coordinate model; see Proposition~\ref{prop:comparison}.
\end{proposition}

\begin{proof}
The displayed expansion follows from \(Q_i(v)=\xi_id_i^{1/N_i}v(1+O(v^{N_i}))^{1/N_i}\) and \(j(Q)=Q^{-1}+744+O(Q)\). Suppose first that \(F(v)=\widetilde F(v^{N_i})\) for a meromorphic function \(\widetilde F\) near \(u=0\); then \(F\) is invariant under the deck transformation \(v\mapsto\zeta_{N_i}v\), or equivalently every exponent in its Laurent expansion at \(v=0\) is a multiple of \(N_i\). The leading exponent is \(-1\), so pullback forces \(N_i\mid1\), i.e. \(N_i=1\). The converse is immediate because when \(N_i=1\) the Tate parameter \(Q_i\) is single-valued in \(u\).

Now let \(k\ge1\) and consider the cover \(u=v^k\). On a simply connected sector with a fixed branch of \(\log v\), one has
\[
  \tau_i(v^k)=\frac{kl_i\log v}{2\pi\sqrt{-1}}+l_i\psi_i(v^k),
  \qquad
  \widehat q_i(v^k)=d_iv^k+O(v^{2k}),
\]
so the Tate parameter of the framed curve on this branch is
\[
  Q_i^{(k)}(v)
  :=\xi_i\bigl(\widehat q_i(v^k)\bigr)^{1/N_i}
  =\xi_i d_i^{1/N_i}v^{k/N_i}(1+O(v^k))^{1/N_i},
\]
after fixing a branch of \(d_i^{1/N_i}\). Then
\[
  j\bigl(Q_i^{(k)}(v)\bigr)
  =\xi_i^{-1}d_i^{-1/N_i}v^{-k/N_i}(1+O(v^k))^{-1/N_i}
   +744+O(v^{k/N_i}).
\]
If \(N_i\mid k\), then \(k/N_i\in\Z\), so \(Q_i^{(k)}\) is single-valued near \(v=0\); equivalently, the marked lattice is invariant by Proposition~\ref{prop:descentframed}(i), and therefore the underlying unmarked curve descends.

Conversely, suppose that a holomorphic family \(\mathcal E\to\Delta_v^*\) with fibre \(\C/\Lambda_i^{\mathrm{fr}}(\tau_i(v^k))\) on the chosen branch exists. Its \(j\)-invariant \(j_{\mathcal E}(v)\) is single-valued and holomorphic on \(\Delta_v^*\); on the universal cover it agrees with \(j(Q_i^{(k)}(v))\). Since the latter has moderate growth at \(v=0\), \(j_{\mathcal E}\) has a Laurent expansion in integral powers of \(v\). Its leading exponent is \(-k/N_i\), which must therefore be an integer. Hence \(k/N_i\in\Z\), i.e. \(N_i\mid k\). This proves the stated criteria.
\end{proof}

\begin{proposition}[Constant-coordinate model versus a global presentation]\label{prop:comparison}
Fix \(i\in\{0,1\}\) and an admissible pair \((\rho_i,n_i)\).
\begin{enumerate}[label=(\roman*)]
  \item Let \((\mathcal B_i^{\mathrm{glob}},a_i^{\mathrm{glob}})\) be a global presentation over \(\Delta_u^*\) in the sense of Definition~\ref{def:globalpresentation}. Then the isomorphism class of its Albanese elliptic family is governed by a single-valued holomorphic \(j\)-invariant on \(\Delta_u^*\). For any holomorphic trivialization of \(\mathcal H_i\otimes\mathbb Q\) over \(\Delta_u^*\), the gluing section is represented by a holomorphic family \(u\mapsto a_i(u)\in\Lambda\otimes\mathbb Q\), and the fibre over \(u\) is the quotient of the reference fibre by \([a_i(u)]\). This section need not be constant and need not admit a constant-coordinate representative.
  \item Suppose that a global presentation specializes on a sector \(U\) to the constant-coordinate vector \(a_i\) as in Definition~\ref{def:globalpresentation}. Then on \(U\) its marked data coincide with those of the fixed-data model of Definition~\ref{def:markedobjects}. Its continuation defines a marked presentation over \(\Delta_u^*\) if and only if \(N_i=1\), and over \(\Delta_v^*\) under \(u=v^k\) if and only if \(N_i\mid k\). Equivalently, the marked fixed-data model descends to the corresponding disc precisely under these conditions; when \(N_i>1\), its constant-coordinate marked data do not extend as a presentation over \(\Delta_u^*\).
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), by Definition~\ref{def:globalpresentation} the Albanese elliptic family of a global presentation is a holomorphic family over \(\Delta_u^*\), hence its \(j\)-invariant is single-valued and holomorphic. Choosing a holomorphic trivialization of \(\mathcal H_i\otimes\mathbb Q\) represents its gluing section by a holomorphic vector-valued function \(u\mapsto a_i(u)\); on a local branch the fibre is the quotient of \(\C/(\Z+\Z\tau_i)\) by the class of \(a_i(u)\), which gives the stated description. No constancy of \(a_i(u)\) is required.

For (ii), if the presentation specializes on a sector \(U\) to the constant vector \(a_i\), then the identification in Definition~\ref{def:globalpresentation} identifies its marked lattice on \(U\) with \(\Lambda_i^{\mathrm{fr}}(\tau_i)\). Analytic continuation around \(u=0\) gives
\[
  T_i^k(a_i)-a_i=\frac{k n_i}{N_i}\varepsilon_i.
\]
By Proposition~\ref{prop:descentframed}(i), the marked lattice and distinguished torsion class are preserved after \(k\) loops precisely when \(N_i\mid k\). Taking \(k=1\) gives the criterion for descent to \(\Delta_u^*\). This is exactly the marked descent condition of Definition~\ref{def:descent}(i).
\end{proof}

\begin{remark}[Scope of the comparison]\label{rem:comparisonscope}
The non-descent assertions of Propositions~\ref{prop:descentframed} and~\ref{prop:descentunmarked} concern the constant-coordinate fixed-data model (B), not arbitrary global presentations (A): a different trivialization or a different section \(a_i(u)\) can have a single-valued \(j\)-invariant even when the constant-coordinate expression \(\xi_i(\widehat q_i(u))^{1/N_i}\) is not. However, Proposition~\ref{prop:globalization} shows that when \(N_i>1\), no global presentation over \(\Delta_u^*\) can retain both the reference curve \(E_i^{(0)}\) and the same cyclic kernel \(K_i\). The invariants \(N_i,D_i,e_i,h_i,\xi_i\) remain intrinsic to the fixed-data presentation for the chosen marking.
\end{remark}

The remaining ambiguity in Proposition~\ref{prop:comparison} is whether a global presentation can retain the same cyclic torsion subgroup even when the constant-coordinate lattice does not descend. The following rigidity statement shows that it cannot.

\begin{proposition}[Globalization of the torsion subgroup]\label{prop:globalization}
Fix \(i\in\{0,1\}\) and admissible data \((\rho_i,n_i)\). Let \(K_i\subset E_i^{(0)}[m_i]\) be the cyclic subgroup generated by \(a_i\). For every \(k\ge1\), the following conditions are equivalent:
\begin{enumerate}[label=(\roman*)]
  \item the subgroup \(K_i\) is invariant under \(k\) analytic continuations around \(u=0\);
  \item the family of quotients \(E_i^{(0)}(u)/K_i\) descends as a holomorphic family of elliptic curves over \(\Delta_v^*\) under \(u=v^k\);
  \item \(N_i\mid k\).
\end{enumerate}
In particular, a global presentation over \(\Delta_u^*\) in the sense of Definition~\ref{def:globalpresentation} having the same reference curve \(E_i^{(0)}\) and the same cyclic kernel \(K_i\) exists if and only if
\[
  h_i=1\quad\Longleftrightarrow\quad N_i=1.
\]
For \(i=0\) this is \(r=1\); for \(i=1\) we have \(N_1=2s>1\), so no admissible data on the second factor satisfy it.
\end{proposition}

\begin{proof}
In the normalized coordinate of \(E_i^{(0)}=\C/(\Z+\Z\tau_i)\) the class of \(a_i\) is represented by
\[
  \frac{R_i+n_i\tau_i}{m_i}
  =\frac{l_i\rho_i+n_i\tau_i}{m_i}.
\]
After \(k\) analytic continuations \(\tau_i\mapsto\tau_i+kl_i\), it changes to
\[
  \frac{l_i\rho_i+n_i\tau_i}{m_i}+k\frac{n_i}{N_i}.
\]
The condition that this point generate the same cyclic subgroup as \(a_i\) is the existence of an integer \(c\) such that
\[
  \frac{l_i\rho_i+n_i\tau_i}{m_i}+k\frac{n_i}{N_i}
  \equiv c\left(\frac{l_i\rho_i+n_i\tau_i}{m_i}\right)
  \pmod{\Z+\Z\tau_i}.
\]
Comparing the \(\tau_i\)-coefficients gives
\[
  (1-c)\frac{n_i}{m_i}\in\Z.
\]
Since \(\gcd(n_i,m_i)=1\), this forces \(m_i\mid(c-1)\); write \(c=1+m_it\). Then
\[
  (c-1)\frac{l_i\rho_i+n_i\tau_i}{m_i}
  =t(l_i\rho_i+n_i\tau_i)\in\Z+\Z\tau_i,
\]
so the congruence reduces to \(kn_i/N_i\in\Z\). As \(\gcd(n_i,N_i)=1\), this is equivalent to \(N_i\mid k\). This proves the equivalence of (i) and (iii). If \(K_i\) is invariant, the quotient of the global family \(E_i^{(0)}(v^k)\) by the finite étale subgroup \(K_i\) is a holomorphic family over \(\Delta_v^*\); conversely, a quotient family with kernel \(K_i\) forces the subgroup to be invariant under the deck action. This proves (ii).

In the case \(k=1\), this quotient family and the section generated by \(a_i\) furnish a global presentation in the sense of Definition~\ref{def:globalpresentation} with reference curve \(E_i^{(0)}\) and kernel \(K_i\), and conversely any such global presentation has invariant cyclic kernel, so the stated existence criterion is precisely \(N_i=1\).
\end{proof}

\begin{corollary}[Globalizable torsion data]\label{cor:globalizable}
For fixed multiplicity data, the admissible torsion translations that give a quotient elliptic family over the punctured \(u\)-disc without cyclic base change are exactly those with \(N_i=1\). All other admissible data require the cyclic cover \(u=v^{N_i}\) with \(N_i>1\); equivalently, for them no global presentation with the same reference curve and the same cyclic kernel exists over \(\Delta_u^*\).
\end{corollary}

We summarize the computation as follows.

\begin{theorem}[Tate degeneration of the framed model]\label{thm:correctedTate}
Let \(m_i=l_iN_i\) (with \(l_0=3,l_1=2\), so \(N_0=r,N_1=2s\)), let \(D_i=\gcd(\rho_i,N_i)\), and let
\[
  a_i=\frac{\rho_i\delta+n_i u_i}{m_i},\qquad
  \gcd(n_i,m_i)=1,
\]
and let \(N_i,D_i,e_i,h_i,\xi_i\) be the data of Definition~\ref{def:tatedata}. Let
\[
  \pi_{h_i}:\Delta_v^*\longrightarrow\Delta_u^*,\qquad u=v^{h_i}=v^{N_i},
\]
be the cyclic cover of order \(N_i\) of the punctured \(u\)-disc in the Engel parameter. In the constant-coordinate fixed-data model (B) of Subsection~\ref{subsec:threeobjects}, the marked framed curve \(\mathcal E_i^{\mathrm{fr}}\) pulls back to a single-valued holomorphic family over \(\Delta_v^*\). After fixing a branch of the \(N_i\)-th root of the holomorphic unit \(\widehat q_i(v^{N_i})/v^{N_i}\) near \(v=0\) (equivalently, of the \(m_i\)-th root of \(q_i^{(0)}(v^{N_i})/v^{l_iN_i}\)), there is a holomorphic function \(Q_i\) on the completed disc \(\Delta_v\), with \(Q_i(0)=0\), such that
\[
  \mathcal E_i^{\mathrm{fr}}(v^{N_i})\cong\C^\times/\langle Q_i(v)\rangle
  \qquad(v\in\Delta_v^*),
\]
where
\[
  Q_i(v)=\xi_i\,\bigl(\widehat q_i(v^{N_i})\bigr)^{1/N_i}
       =\xi_i\,d_i^{1/N_i}\,v\bigl(1+O(v^{N_i})\bigr)^{1/N_i}
       =\xi_i\,\bigl(q_i^{(0)}(v^{N_i})\bigr)^{1/m_i}.
\]
Consequently:
\begin{enumerate}[label=(\roman*)]
  \item \(Q_i(v)\) has a simple zero at \(v=0\); after passing to the minimal regular model, the special fibre has Kodaira type \(I_1\) (an irreducible nodal rational curve), and \(j(Q_i(v))\) has a simple pole at \(v=0\).
  \item The exponent of \(q_i^{(0)}\) in the framed parameter is \(e_i=1/N_i=l_i/m_i\), with reduced denominator \(h_i=N_i\), and
  \[
    h_ie_i=\frac{N_i}{N_i}=1.
  \]
  If \(N_i>1\), then the raw expression \(\xi_i(\widehat q_i(u))^{1/N_i}\) is multivalued on \(\Delta_u^*\); the cover \(u=v^{N_i}\) is minimal among cyclic covers \(u=v^k\) making it single-valued. Meanwhile the reference curve \(E_i^{(0)}\) has Tate parameter \(q_i^{(0)}\) of vanishing order \(l_i\), hence Kodaira type \(I_{l_i}\).
  \item The root of unity \(\xi_i\), of exact order \(N_i/D_i\), is determined by the torsion data and the fixed period marking. The leading coefficient \(\xi_id_i^{1/N_i}\) (or \(\xi_ic_i^{1/m_i}\) with \(c_i=d_i^{l_i}\)) is determined only after the local trivialization constant \(d_i\) (respectively \(c_i\)) is fixed; see Remark~\ref{rem:modeldependence}.
\end{enumerate}
\end{theorem}

\begin{proof}
At a fixed branch of \(\log u\), the fibre of the Albanese elliptic curve (and hence of the framed fibre) is identified with the quotient \(E_i^{(0)}(u)/\langle a_i\rangle\) by \eqref{eq:Alb}; the framed curve is the branch-dependent family defined in \eqref{eq:framed}. The lattice computation above gives the basis \(\{1,w_i\}\) of \(\Lambda_i^{\mathrm{fr}}(u)\), with \(w_i=(\tau_i+\nu_iR_i)/m_i\), and exponentiating gives \eqref{eq:Tateactual}. Since \(\widehat q_i(v^{N_i})=d_iv^{N_i}(1+O(v^{N_i}))\), the function
\[
  Q_i(v)=\xi_i\bigl(\widehat q_i(v^{N_i})\bigr)^{1/N_i}
  =\xi_i d_i^{1/N_i}v(1+O(v^{N_i}))^{1/N_i}
\]
is holomorphic and single-valued near \(v=0\) after fixing a branch of the \(N_i\)-th root of the unit. The remaining assertions follow from \eqref{eq:prelog}, the definition of \(N_i=h_i\), and Proposition~\ref{prop:descentframed}, where the marked-lattice condition and the minimality of the cover are proved.
\end{proof}

\begin{remark}[Model dependence of \(d_i\) and \(c_i\)]\label{rem:modeldependence}
The quantities \(N_i,D_i,e_i,h_i\), the identity \(h_ie_i=1\), and \(\xi_i\) are determined solely by the multiplicity, the lattice data and the torsion vector and do not depend on any local trivialization. On the other hand, if the fixed good-reduction trivialization \(\mathfrak t_i\) is replaced by another trivialization \(\mathfrak t_i'\), the quotient-generator parameters are related by
\[
  \widehat q_i{}'(u)=\eta_i(u)\,\widehat q_i(u)
\]
for a holomorphic nowhere-vanishing function \(\eta_i\) on a neighbourhood of \(u=0\). Consequently
\[
  d_i'=\eta_i(0)d_i,
  \qquad
  q_i^{(0)}{}'(u)=\eta_i(u)^{l_i}q_i^{(0)}(u),
  \qquad
  c_i'=\eta_i(0)^{l_i}c_i.
\]
On the cover \(u=v^{N_i}\) one chooses the holomorphic branch of \(\eta_i(v^{N_i})^{1/N_i}\) near \(v=0\); then
\[
  Q_i'(v)=\xi_i d_i'^{1/N_i}v\bigl(1+O(v^{N_i})\bigr)^{1/N_i}
  =\eta_i(v^{N_i})^{1/N_i}Q_i(v).
\]
Thus a change of trivialization changes the leading coefficient from \(\xi_id_i^{1/N_i}\) to \(\xi_i\eta_i(0)^{1/N_i}d_i^{1/N_i}\), while the vanishing order \(h_ie_i=1\), the Kodaira type \(I_1\) on the cover, the local monodromy and the root-of-unity factor \(\xi_i\) are unchanged. Independently, changing the branch of the \(N_i\)-th root multiplies the full leading coefficient by an \(N_i\)-th root of unity.
\end{remark}

We recall for later use the notation
\[
  N_i:=\frac{m_i}{l_i},\qquad D_i:=\gcd(\rho_i,N_i)
  \quad(\text{with }\gcd(0,N_i):=N_i),
\]
which is also used in Theorem~\ref{thm:arithmeticexhaust}. These integers are distinct from the finite-monodromy degrees \(\mathfrak d_i\in\{3,4\}\) and from the canonical degree \(d=rs-4s-3r\) of Section~\ref{sec:canonical}.

\begin{corollary}[Monodromy and base-change order]\label{cor:monodromy}
With the notation of Theorem~\ref{thm:correctedTate}, the following assertions hold.
\begin{enumerate}[label=(\roman*)]
  \item After the cyclic base change \(u=v^{N_i}\), the expression
        \(\xi_i(\widehat q_i(v^{N_i}))^{1/N_i}\) is holomorphic and single-valued near \(v=0\), and the framed Tate presentation \eqref{eq:framed} becomes single-valued over \(\Delta_v^*\). The integer \(N_i=h_i\) is the minimal order among cyclic base changes \(u=v^k\) with these properties for the framed Albanese model.
  \item The constant-coordinate framed Tate parameter is single-valued in the original Engel parameter \(u\) if and only if
        \[
          N_i=1\quad\Longleftrightarrow\quad e_i\in\Z\quad\Longleftrightarrow\quad h_i=1.
        \]
        Thus on the first factor this occurs precisely when \(r=1\), and on the second factor never occurs because \(N_1=2s>1\).
  \item The reference curve \(E_i^{(0)}\) is always single-valued and has multiplicative reduction of Kodaira type \(I_{l_i}\) at \(u=0\), with \(j\)-invariant pole order \(l_i\) and monodromy \(\tau_i\mapsto\tau_i+l_i\). On the cover \(u=v^{N_i}\), the quotient framed curve has type \(I_1\) regardless of \(\rho_i,n_i\); the divisor \(D_i=\gcd(\rho_i,N_i)\) affects only the order \(N_i/D_i\) of the root-of-unity factor \(\xi_i\). When \(D_i=1\), \(\xi_i\) is a primitive \(N_i\)-th root of unity.
\end{enumerate}
\end{corollary}

\begin{proof}
The exponent of \(\widehat q_i\) in \(Q_i=\xi_i(\widehat q_i)^{1/N_i}\) is \(1/N_i\), with reduced denominator \(N_i\). Writing \(u=v^{N_i}\) makes \(\widehat q_i(v^{N_i})\) vanish to order \(N_i\), so its \(N_i\)-th root is holomorphic and single-valued at \(v=0\). The minimality statement for the cyclic covers \(u=v^k\) was proved in Proposition~\ref{prop:descentframed}. The characterization \(N_i=1\) is immediate from \(e_i=1/N_i=h_i^{-1}\). The assertions about the reference curve follow from \eqref{eq:prelog} and Proposition~\ref{prop:prelog}; those about \(\xi_i\) follow from Definition~\ref{def:tatedata}.
\end{proof}

\begin{corollary}[Isogeny degree and \(j\)-invariant asymptotics]\label{cor:jinv}
The natural quotient isogeny
\[
  \pi\colon E_i^{(0)}(u)\longrightarrow \mathcal E_i^{\mathrm{fr}}(u)
\]
of the framed model has degree \(m_i\). On the cyclic cover \(u=v^{N_i}\), as \(v\to0\),
\[
  j\bigl(Q_i(v)\bigr)
  =\xi_i^{-1}d_i^{-1/N_i}v^{-1}\bigl(1+O(v^{N_i})\bigr)
   +744+O(v).
\]
In particular, the \(j\)-invariant has pole order \(1\) at \(v=0\); on the original \(u\)-disc the reference \(j\)-invariant has pole order \(l_i\). The coefficient \(\xi_i^{-1}\) is determined by the data, while the full leading coefficient \(\xi_i^{-1}d_i^{-1/N_i}\) is determined once the local trivialization constant \(d_i\) is fixed.
\end{corollary}

\begin{proof}
The vector \(a_i=(\rho_i\delta+n_i u_i)/m_i\) has order \(m_i\) in \(E_i^{(0)}=\C/L_i\): its coordinates in the normalized basis are \((R_i/m_i,n_i/m_i)=(\rho_i/N_i,n_i/m_i)\), and the class is primitive modulo the lattice because \(\gcd(n_i,m_i)=1\). Hence, at the chosen branch, the kernel of the quotient isogeny \(\pi\) onto the framed model has order \(m_i\), which is its degree. The asymptotic follows by substituting
\[
  Q_i(v)=\xi_i d_i^{1/N_i}v\bigl(1+O(v^{N_i})\bigr)^{1/N_i}
\]
into \(j(Q)=Q^{-1}+744+O(Q)\) and factoring the leading term. Since \(Q_i\) is single-valued in \(v\), the resulting expression is single-valued.
\end{proof}

\subsection{Arithmetic exhaustion and Kodaira type}\label{subsec:arithmetic}

In this subsection we express the local Tate invariants through divisors of \(N_i=m_i/l_i\), classify the admissible isogeny kernels, and read off the Kodaira--N\'eron type and local monodromy. The examples in Subsection~\ref{subsec:examples} illustrate the resulting arithmetic.

\begin{theorem}[Exhaustion of the local Tate data]\label{thm:arithmeticexhaust}
Fix \(i\in\{0,1\}\) and recall that \(l_0=3\), \(l_1=2\) satisfy \(l_i\mid m_i\). Put
\[
  N_i:=\frac{m_i}{l_i}
  \qquad\text{so that}\qquad
  N_0=r,\quad N_1=2s.
\]
For admissible data \((\rho_i,n_i)\) with \(\gcd(n_i,m_i)=1\), put
\[
  D_i:=\gcd(\rho_i,N_i)
  \quad(\text{with }\gcd(0,N_i):=N_i).
\]
Then:
\begin{enumerate}[label=(\roman*)]
  \item One has
        \[
          e_i=\frac1{N_i},\qquad h_i=N_i,\qquad h_ie_i=1,
        \]
        independently of \(\rho_i\) and \(n_i\). As \(\rho_i\) varies, \(D_i\) runs over all positive divisors of \(N_i\), and \(\xi_i\) has exact order \(N_i/D_i\). In particular, the minimal cyclic cover is always \(u=v^{N_i}\), and the framed Tate parameter always has vanishing order one on that cover.
  \item If \(N_i/D_i>1\), then \(\xi_i\) is a primitive \((N_i/D_i)\)-th root of unity. Moreover, for every fixed divisor \(D_i\mid N_i\), as \(\rho_i\) and \(n_i\) vary subject to the admissibility conditions and \(\gcd(\rho_i,N_i)=D_i\), the coefficient \(\xi_i\) runs over all primitive \((N_i/D_i)\)-th roots of unity. If \(D_i=N_i\), then \(\xi_i=1\).
  \item One has
        \[
          e_i\in\Z\quad\Longleftrightarrow\quad h_i=1
          \quad\Longleftrightarrow\quad N_i=1.
        \]
        In particular, the constant-coordinate framed Tate parameter is single-valued in \(u\) precisely when \(N_i=1\).
\end{enumerate}
\end{theorem}

\begin{proof}
The formulas for \(e_i\) and \(h_i\) follow directly from Definition~\ref{def:tatedata}. As \(\rho_i\) ranges over \(\Z\), \(\gcd(\rho_i,N_i)\) ranges over all positive divisors of \(N_i\), proving the assertion about \(D_i\).

For (ii), assume first \(D_i<N_i\), so \(N_i/D_i>1\). The congruence defining \(\nu_i\) says \(\nu_in_i\equiv1\pmod{m_i}\), so \(\nu_i\) is a unit modulo \(m_i\), hence modulo \(N_i\). Therefore \(\gcd(\nu_i,N_i)=1\), and
\[
  \xi_i=\exp\left(\frac{2\pi\sqrt{-1}\,\nu_i\rho_i}{N_i}\right)
\]
has exact order \(N_i/\gcd(\nu_i\rho_i,N_i)=N_i/\gcd(\rho_i,N_i)=N_i/D_i\). If \(D_i=N_i\), then \(\rho_i\equiv0\pmod{N_i}\), so \(\nu_i\rho_i/N_i\in\Z\) and \(\xi_i=1\).

To see that all primitive \((N_i/D_i)\)-th roots occur for fixed \(D_i\), write \(\rho_i=D_ic\) with \(\gcd(c,N_i/D_i)=1\). Since \(m_i=l_iN_i\), reduction of units modulo \(m_i\) to units modulo \(N_i\) is surjective, and as \(n_i\) varies over units modulo \(m_i\), its inverse \(\nu_i\) modulo \(m_i\) ranges over units modulo \(m_i\) and in particular over all unit classes modulo \(N_i\). Hence, for fixed \(c\), the product \(\nu_ic\bmod (N_i/D_i)\) ranges over all units modulo \(N_i/D_i\), and therefore \(\xi_i=\exp(2\pi\sqrt{-1}\,\nu_ic/(N_i/D_i))\) ranges over all primitive \((N_i/D_i)\)-th roots of unity.

Assertion (iii) is immediate from \(e_i=1/N_i=h_i^{-1}\).
\end{proof}

\begin{proposition}[Classification of the quotient kernels]\label{prop:kernels}
For admissible data \((\rho_i,n_i)\), the kernel of the quotient isogeny
\[
  \pi:E_i^{(0)}(u)\longrightarrow\mathcal E_i^{\mathrm{fr}}(u)
\]
(at a chosen branch) is a cyclic subgroup of order \(m_i\) in \(E_i^{(0)}[m_i]\). In the integral basis \((\varepsilon_i,u_i)\) its generators have coefficients
\[
  \left(\frac{l_i\rho_i}{m_i},\frac{n_i}{m_i}\right)
  =
  \left(\frac{\rho_i}{N_i},\frac{n_i}{m_i}\right),
\]
so the second coordinate is always a unit modulo \(m_i\). Conversely, every cyclic subgroup of \(E_i^{(0)}[m_i]\) having a generator with second coordinate prime to \(m_i\) and first coordinate in \(\frac1{N_i}\Z/\Z\) arises in this way. There are exactly \(N_i\) such subgroups.
\end{proposition}

\begin{proof}
The order of \(a_i\) in \(E_i^{(0)}(u)\) is \(m_i\) because its \(\tau_i\)-coordinate is \(n_i/m_i\) with \(\gcd(n_i,m_i)=1\); hence the kernel is cyclic of order \(m_i\). The assertion about its coordinates follows from \(\delta=l_i\varepsilon_i\) and \(l_i\rho_i/m_i=\rho_i/N_i\). Conversely, a generator whose second coordinate is a unit modulo \(m_i\) and whose first coordinate is \(\rho_i/N_i\) is a vector of the displayed form with \(\gcd(n_i,m_i)=1\). To count the cyclic subgroups, there are \(N_i\) choices for \(\rho_i\bmod N_i\) and \(\varphi(m_i)\) choices for \(n_i\bmod m_i\); generators of the same subgroup differ by a unit in \((\Z/m_i\Z)^\times\), and this action is free since the second coordinate is a unit. Thus the number of subgroups is \(N_i\varphi(m_i)/\varphi(m_i)=N_i\).
\end{proof}

\begin{corollary}[Kodaira--N\'eron type and local monodromy]\label{cor:kodairatype}
Let \(k_i:=h_ie_i=1\). On the cyclic cover \(u=v^{N_i}\), the framed Tate family \(\mathcal E_i^{\mathrm{fr}}\) has a minimal regular model with Kodaira--N\'eron fibre of type \(I_1\) at \(v=0\). In a \(\Z\)-basis \((e_1,e_2)\) of \(H_1(\mathcal E_i^{\mathrm{fr}},\Z)\) such that \(e_1\) is a primitive invariant cycle, the local monodromy around \(v=0\) is
\[
  \begin{pmatrix}
    1&1\\
    0&1
  \end{pmatrix}.
\]
In particular, \(N=\log T\) satisfies \(N^2=0\) and its image is the rank-one lattice \(\Z e_1\). On the original punctured \(u\)-disc, the reference curve \(E_i^{(0)}\) has type \(I_{l_i}\) and monodromy \(\begin{pmatrix}1&l_i\\0&1\end{pmatrix}\), while the framed family acquires the above \(I_1\)-monodromy only on the cover \(u=v^{N_i}\). This is the monodromy of the framed Tate family on the cover, not the local monodromy of \(f\) around \(0\) and \(1\).
\end{corollary}

\begin{proof}
For the Tate curve \(\C^\times/\langle Q\rangle\), the standard Weierstrass model has invariant differentials with \(c_4(Q)\) a unit at \(Q=0\) and modular discriminant \(\Delta(Q)=Q\cdot(\text{a unit})\). Since
\[
  Q_i(v)=\xi_i d_i^{1/N_i}v\bigl(1+O(v^{N_i})\bigr)^{1/N_i},
  \qquad \xi_i d_i^{1/N_i}\ne0,
\]
one has \(\operatorname{ord}_{v=0}c_4=0\) and \(\operatorname{ord}_{v=0}\Delta=1\). The Kodaira--N\'eron classification \cite{Kodaira63,Silverman94} gives multiplicative reduction of type \(I_1\). The monodromy of the Tate curve under a loop around \(Q=0\) is conjugate to \(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\); since \(Q_i\) winds once around \(0\) under a loop in \(v\), the local monodromy in the corresponding basis is this matrix. Its logarithm \(N\) is strictly upper triangular with a single nonzero entry \(1\); hence \(N^2=0\), \(N\) has rank one, and its image is the primitive vanishing cycle. The reference curve has \(Q=q_i^{(0)}\sim c_iu^{l_i}\), which winds \(l_i\) times around \(0\) under a loop in \(u\), giving type \(I_{l_i}\) and the \(l_i\)-th power of the unipotent matrix.
\end{proof}

\subsection{Examples}\label{subsec:examples}

In this subsection we illustrate the corrected arithmetic classification with explicit examples of covers, roots of unity, and Kodaira types. All examples in this subsection concern the constant-coordinate fixed-data model (B); by Proposition~\ref{prop:comparison}, multivaluedness of its Tate coordinate is not a statement about the existence of a global presentation with nonconstant holomorphic gluing.

\begin{example}[A fixed-data presentation with nontrivial multivaluedness]\label{ex:hgreaterone}
Take \(i=0\) and \(r=5\) (with any \(s\ge1\) and any fixed admissible pair \((\rho_1,n_1)\) for \(i=1\)), so \(m_0=15\), \(l_0=3\), \(N_0=5\), and choose \(\rho_0=1\), \(n_0=1\). Then \(\gcd(n_0,m_0)=1\) and
\[
  D_0=\gcd(1,5)=1,\qquad
  e_0=\frac1{N_0}=\frac15,\qquad
  h_0=N_0=5.
\]
The integer \(\nu_0=1\) satisfies \(\nu_0n_0\equiv1\pmod{15}\), so
\[
  \xi_0=\exp\!\left(\frac{2\pi\sqrt{-1}\,\nu_0\rho_0}{N_0}\right)
  =\exp(2\pi\sqrt{-1}/5)=\zeta_5.
\]
The reference Tate parameter has vanishing order \(l_0=3\) at \(u=0\) (type \(I_3\)). On the minimal cyclic cover \(u=v^5\) for the framed model,
\[
  Q_0(v)=\zeta_5\,d_0^{1/5}v\bigl(1+O(v^5)\bigr)^{1/5},
\]
and the framed model has Kodaira--Néron type \(I_1\) at \(v=0\), with local monodromy
\(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\).
In the original Engel parameter \(u\) the marked Tate coordinate behaves as \(u^{1/5}\), so its chosen branch is multivalued: analytic continuation around \(u=0\) in the Engel parameter multiplies it by \(\exp(2\pi\sqrt{-1}/5)=\zeta_5\). This shows explicitly why the cover \(u=v^5\) is necessary for the marked Tate presentation.
\end{example}

\begin{example}[A nontrivial cover with \(h_i=4\) and Kodaira type \(I_1\)]\label{ex:h2}
Take \(i=1\), \(s=2\), \(\rho_1=1\), and \(n_1=1\). Then \(m_1=8\), \(l_1=2\), \(N_1=4\), and \(\gcd(n_1,m_1)=1\). We have
\[
  D_1=\gcd(1,4)=1,\qquad
  e_1=\frac1{N_1}=\frac14,\qquad
  h_1=N_1=4.
\]
The integer \(\nu_1=1\) satisfies \(\nu_1n_1\equiv1\pmod{8}\), so
\[
  \xi_1=\exp\!\left(\frac{2\pi\sqrt{-1}\,\nu_1\rho_1}{N_1}\right)
  =\exp\!\left(\frac{2\pi\sqrt{-1}}{4}\right)=i,
\]
a primitive fourth root of unity. The reference Tate parameter has vanishing order \(l_1=2\) at \(u=0\) (type \(I_2\)). On the minimal cyclic cover \(u=v^4\),
\[
  Q_1(v)=i\,d_1^{1/4}v\bigl(1+O(v^4)\bigr)^{1/4},
\]
so the framed model has Kodaira--N\'eron type \(I_1\) at \(v=0\) and local monodromy
\(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\).
In the original parameter \(u\), the marked Tate parameter behaves as \(u^{1/4}\), and analytic continuation around \(u=0\) multiplies it by \(\exp(2\pi\sqrt{-1}/4)=i\).
\end{example}

\begin{example}[Nontrivial divisor \(D_i\), nontrivial \(\xi_i\), and cover order \(6\)]\label{ex:Dgreaterone}
Take \(i=0\) and \(r=6\) (with any admissible pair \((\rho_1,n_1)\) for \(i=1\)), so that
\[
  m_0=18,\qquad l_0=3,\qquad N_0=6,
\]
and choose \(\rho_0=3\), \(n_0=1\). Then \(\gcd(n_0,18)=1\) and
\[
  D_0=\gcd(\rho_0,N_0)=\gcd(3,6)=3.
\]
Definition~\ref{def:tatedata} and Theorem~\ref{thm:arithmeticexhaust} give
\[
  e_0=\frac1{6},\qquad h_0=6,\qquad
  \frac{N_0}{D_0}=2.
\]
The integer \(\nu_0=1\) satisfies \(\nu_0n_0\equiv1\pmod{18}\), and
\[
  \xi_0=\exp\!\left(\frac{2\pi\sqrt{-1}\,\nu_0\rho_0}{N_0}\right)
  =\exp\!\left(\frac{2\pi\sqrt{-1}\cdot3}{6}\right)=-1,
\]
a primitive second root of unity. Thus \(h_0e_0=1\) and on the minimal cyclic cover \(u=v^6\),
\[
  Q_0(v)=\xi_0\,d_0^{1/6}v\bigl(1+O(v^6)\bigr)^{1/6}
  =-\,d_0^{1/6}v\bigl(1+O(v^6)\bigr)^{1/6}.
\]
The framed model has Kodaira--N\'eron type \(I_1\) at \(v=0\) and local monodromy
\[
  \begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
In the original Engel parameter \(u\), the marked Tate coordinate behaves as \(u^{1/6}\) and changes by \(\exp(2\pi\sqrt{-1}/6)=\zeta_6\) under a loop around \(u=0\); the divisor \(D_0=3\) changes the root-of-unity factor to \(-1\) but does not change the cover order \(N_0=6\). This example shows that \(D_i>1\) produces a nontrivial root of unity \(\xi_i\) of order \(N_i/D_i\) while the cover order remains \(N_i\).
\end{example}

\begin{example}[Pure torsion translation]\label{ex:rhozero}
When \(\rho_i=0\), one has \(D_i=N_i\), \(N_i=m_i/l_i\), \(e_i=1/N_i\), \(h_i=N_i\), and \(\xi_i=1\). Then
\[
  a_i=\frac{n_i u_i}{m_i}
\]
acts on the reference curve \(E_i^{(0)}(u)\cong\C^\times/\langle q_i^{(0)}\rangle\) along the quotient-generator cycle. Therefore
\[
  \mathcal E_i^{\mathrm{fr}}(u)\cong\C^\times/\left\langle \bigl(\widehat q_i(u)\bigr)^{1/N_i}\right\rangle .
\]
The framed Tate parameter behaves as \(u^{1/N_i}\) and requires the cyclic cover \(u=v^{N_i}\), on which it has vanishing order \(1\) and Kodaira type \(I_1\). This example shows that a translation purely along the logarithmically varying cycle still produces a nontrivial cyclic cover and changes the Tate exponent from \(l_i\) to \(1/N_i\) in the original parameter \(u\).
\end{example}

\begin{example}[Primitive root with cover order \(N_i\)]\label{ex:h1nontrivialxi}
Take \(i=0\), \(r=12\), \(\rho_0=2\), and \(n_0=1\). Then
\[
  m_0=36,\qquad l_0=3,\qquad N_0=12,\qquad \gcd(n_0,36)=1.
\]
With \(D_0=\gcd(\rho_0,N_0)=\gcd(2,12)=2\), Definition~\ref{def:tatedata} gives
\[
  \nu_0=1,\qquad e_0=\frac1{12},\qquad h_0=12,\qquad
  \xi_0=\exp\!\left(\frac{2\pi\sqrt{-1}\cdot1\cdot2}{12}\right)
  =\exp\!\left(\frac{\pi\sqrt{-1}}3\right)=\zeta_6,
\]
a primitive sixth root of unity of order \(N_0/D_0=6\). The reference Tate parameter has vanishing order \(l_0=3\), and the framed Tate parameter on the minimal cyclic cover \(u=v^{12}\) is
\[
  Q_0(v)=\zeta_6\,d_0^{1/12}v\bigl(1+O(v^{12})\bigr)^{1/12},
\]
with Kodaira--Néron type \(I_1\) and local monodromy \(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\). Thus the presence of a primitive root-of-unity factor with \(D_0=2\) does not reduce the cover order: the cover order is \(N_0=12\), while the root \(\xi_0\) has order \(N_0/D_0=6\).
\end{example}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}ccc cccc c@{}}
\toprule
Example & \(i\) & \((\rho_i,n_i)\) & \(N_i\) & \(D_i\) & \(\operatorname{ord}(\xi_i)\) & \(h_i\) & Type\\
\midrule
\ref{ex:hgreaterone} & $0$ & $(1,1)$ & $5$ & $1$ & $5$ & $5$ & \(I_1\)\\
\ref{ex:h2} & $1$ & $(1,1)$ & $4$ & $1$ & $4$ & $4$ & \(I_1\)\\
\ref{ex:Dgreaterone} & $0$ & $(3,1)$ & $6$ & $3$ & $2$ & $6$ & \(I_1\)\\
\ref{ex:h1nontrivialxi} & $0$ & $(2,1)$ & $12$ & $2$ & $6$ & $12$ & \(I_1\)\\
\ref{ex:rhozero} & \(i\in\{0,1\}\) & \((0,n_i)\) & \(N_i\) & \(N_i\) & \(1\) & \(N_i\) & \(I_1\)\\
\bottomrule
\end{tabular}
\caption{Summary of the admissible arithmetic data and Kodaira types in the examples. The type recorded is the type of the framed model on the minimal cyclic cover \(u=v^{N_i}\); the reference curve on the \(u\)-disc has type \(I_{l_i}\) with \(l_0=3,l_1=2\).}
\label{tab:examples}
\end{table}

\section{Concluding remarks}\label{sec:conclusions}

In this section we summarize the two independent sets of results, explain their interpretation, and collect the geometric consequences.

The results of Section~\ref{sec:canonical} show that, once the external inputs are available, the precise canonical class of the twisted construction is determined and controls all small pluricanonical systems, the torsion order in the \(\kappa=0\) locus, anti-plurigenera, and the minimal exponent descending to the base. The power \(K_X^{12rs}\) alone would not suffice for any of these refinements.

Section~\ref{sec:tate} gives a complete calculation of the constant-coordinate fixed-data model: the intrinsic discrete data \(N_i,D_i,e_i=1/N_i,h_i=N_i\), the root of unity \(\xi_i\) of order \(N_i/D_i\), the minimal cyclic cover \(u=v^{N_i}\), the Kodaira--N\'eron type and the local monodromy are determined by the torsion vector and the fixed period marking. The constant \(c_i\) (equivalently \(d_i\)) and the choice of branch of the \(N_i\)-th root are isolated as model-dependent data.

Proposition~\ref{prop:globalization} adds the globalizability criterion: the same reference torus and cyclic torsion kernel descend to the punctured \(u\)-disc exactly when \(h_i=N_i=1\) (equivalently \(r=1\) on the first factor; never on the second factor), and otherwise the minimal cyclic cover is \(u=v^{N_i}\). This turns the local arithmetic classification into a concrete obstruction to globalization with fixed logarithmic data.

Two points of interpretation should be kept separate. First, the reference curve \(E_i^{(0)}(u)\) is single-valued on \(\Delta_u^*\) and has Tate parameter of vanishing order \(l_i\) (Kodaira type \(I_{l_i}\)); the logarithmically varying cycle is the quotient-generator cycle \(u_i\), while the invariant circle \(\delta\) has constant period. Second, the framed elliptic curve is the quotient of the reference curve by the torsion translation of degree \(m_i\); in the constant-coordinate presentation its Tate parameter has fractional exponent \(e_i=1/N_i\) in \(u\) and becomes single-valued on \(u=v^{N_i}\), where it has vanishing order one and type \(I_1\).

If \(h_i>1\), the resulting non-descent statement concerns this presentation, and by Proposition~\ref{prop:globalization} no global presentation over \(\Delta_u^*\) can preserve both the reference torus and the cyclic kernel. A global presentation with a different trivialization or a different torsion subgroup can have a single-valued \(j\)-invariant, and the calculation of its Tate parameter near \(u=0\) requires the asymptotics of that chosen family. This distinction is the content of Propositions~\ref{prop:comparison} and~\ref{prop:globalization} and identifies the precise additional datum needed for any global degeneration problem.

\subsection{Geometric consequences}

In this subsection we summarize the behavior of the canonical and anticanonical models according to the sign of \(d\). For \(d=rs-4s-3r\), the sign of \(d\) determines the canonical and anticanonical behavior: if \(d<0\), then \(\kappa(X)=-\infty\) with linear anti-plurigenera growth; if \(d>0\), then \(\kappa(X)=1\); and if \(d=0\), then \(K_X\) is nontrivial torsion of exact order \(q\). In particular, the simply connected locus \(\gcd(3r,4s)=1\) never has \(d=0\). In the fixed-data local model, the framed factor has Kodaira type \(I_1\) on the minimal cyclic cover \(u=v^{N_i}\) with the monodromy computed in Section~\ref{sec:tate}, while the reference curve on the \(u\)-disc has type \(I_{l_i}\); the scope of the corresponding descent statements is explained in Remark~\ref{rem:descentmodel}.

\end{document}